%% file: hermite.tex
\documentclass[11pt,a4paper]{article}
\newcommand{\PaperTitle}{Sharp Hermite approximation for long runs of a random completely multiplicative function}
\newcommand{\TitleLines}{Sharp Hermite approximation for long runs\\[.12em]of a random completely multiplicative function}
\newcommand{\ShortTitle}{Hermite approximation for long multiplicative runs}
\input{style.tex}

\newcommand{\dTV}{d_{\mathrm{TV}}}
\newcommand{\Law}{\mathcal L}
\newcommand{\cD}{\mathcal D}
\newcommand{\cH}{\mathcal H}
\newcommand{\cU}{\mathcal U}

\newcommand{\cT}{\mathcal T}
\newcommand{\cS}{\mathcal S}
\newcommand{\err}{N^{-3/2+\eps}}
\newcommand{\exacterr}{N^{-\gamma+\eps}}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cG}{\mathcal G}

\newcommand{\delt}[1]{\Delta^{*#1}}
\newcommand{\po}{\Pi_\mu}
\newcommand{\Exp}{\exp_*}

\begin{document}
\frontmatterRMF
\begin{abstract}
Let \(f\) be completely multiplicative with independent fair signs at
the primes. Count the starts in \([N,2N)\) of constant runs of length
at least \(L=\log_2 N+O(1)\), including both signs. The Hermite law with
the same mean and variance allows Poisson jumps of sizes one and two.
We determine the signed leading error of this approximation in
\(\ell^1\). Its size is \(L^2 N^{-41/30}\) with an explicit coefficient
depending on \(N2^{-L}\) and \(L\bmod 30\). The leading term comes from
triples of windows in the ratio \(10:12:15\). Twelve rational triples
suffice for an additive error \(O_\varepsilon(N^{-3/2+\varepsilon})\).
With the exact third factorial cumulant, a three-jump law has error
\(O_\varepsilon(N^{-2+(2/3)\log 2+\varepsilon})\).
Using arithmetic estimates from the earlier second-order analysis,
we group the windows by repeated rational matches and bound the
dependence between groups. This also gives the full equivalent
for the quadratic Poisson--Charlier error. We optimize the parameters
of the approximating laws and retain all start positions in a signed
expansion. An event at four positions in the ratio \(8:10:12:15\)
detects an error of order at least \(L^3N^{-2}\) in that expansion.
For alternating runs the leading pair ratio changes from \(2:3\)
to \(3:5\).
\end{abstract}
\begingroup\small\linespread{.94}\selectfont
\tableofcontents
\endgroup
\input{problem.tex}
\input{spaces.tex}
\input{geometry.tex}

\input{links.tex}

\input{extensions.tex}

\input{profiles.tex}
\input{tail.tex}

\input{law.tex}

\input{fourth.tex}

\input{alternating.tex}
\input{fitting.tex}
\section*{AI assistance and verification}
OpenAI Codex (GPT-6) developed the arguments, wrote and revised the text,
performed the internal reviews and literature searches, and prepared
the files and checks. Lean 4 with Mathlib was used to prove the finite
classification of the twelve rational triples, the finite test for
an additional fourth window, the gap below the maximum
and a real inequality for interval intersections. Python was used to
check the residue calculations, arithmetic progressions, pair
contributions, finite stopping identities and the optimization. The other arguments are written proofs.
The earlier work \cite{PoulyP1} describes its own AI assistance and
formalization. No independent review or formal verification of this
article as a whole is claimed.
\phantomsection\addcontentsline{toc}{section}{References}\input{references.tex}
\end{document}

%% file: style.tex
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,top=27mm,bottom=29mm,left=29mm,right=29mm,headheight=14pt,headsep=6mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{xcolor,booktabs,enumitem,fancyhdr}
\usepackage{titlesec}
\usepackage{hyperref}
\definecolor{ink}{HTML}{182E42}
\definecolor{link}{HTML}{155474}
\hypersetup{colorlinks=true,linkcolor=link,urlcolor=link,citecolor=link,
  pdfauthor={Brice Pouly},pdftitle={\PaperTitle},bookmarksnumbered=true,bookmarksopen=false}
\setlist{nosep,topsep=.4em,leftmargin=*}
\titleformat{\section}{\normalfont\large\bfseries\color{ink}}{\thesection}{.8em}{}
\titleformat{\subsection}{\normalfont\normalsize\bfseries\color{ink}}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{2.8ex plus .9ex minus .3ex}{1.3ex plus .4ex}
\titlespacing*{\subsection}{0pt}{2.2ex plus .7ex minus .2ex}{.8ex plus .2ex}
\newcommand{\frontmatterRMF}{%
 \thispagestyle{plain}
 \begin{center}
 {\LARGE\bfseries\color{ink}\TitleLines\par}
 \vspace{.9em}{\large Brice Pouly\par}
 \vspace{.45em}{\small Research and writing with AI assistance\par}
 \end{center}\vspace{.25em}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{hyp}[thm]{Hypothesis}
\theoremstyle{remark}

\numberwithin{equation}{section}
\DeclareMathOperator{\rad}{rad}

\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\Var}{Var}

\newcommand{\eps}{\varepsilon}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\R}{\mathbb R}

\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\one}{\mathbf1}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\oa}[2]{\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/#1}{#2}}

%% file: problem.tex
\section{How far does a double jump take us?}\label{sec:open}

If two long runs are favoured by the same prime signs, a Poisson model
can count them by a single jump of size two. How accurately does this
describe the distribution once the rates of single and double jumps
are chosen to give the exact mean and variance?

Let the \(f(\ell)\), for \(\ell\) prime, be independent and uniform
on \(\{-1,1\}\). Extend by \(f(mn)=f(m)f(n)\). Fix \(C>0\). Throughout
the paper \(N\ge2\) and \(L\ge1\) are integers with
\[
  |L-\log_2N|\le C,\qquad
  I_N=[N,2N)\cap\Z,\qquad B=L+1,\qquad p=2^{-L},\qquad \lambda=Np.
\]
Write
\[
 J_x=\one_{\{f(x-1)=-f(x),\ f(x)=\cdots=f(x+L-1)\}},\qquad
 Z=\sum_{x\in I_N}J_x .
\]
Thus a run starting before \(N\) is excluded, and a counted run may
continue past \(2N\). With \((z)_j=z(z-1)\cdots(z-j+1)\),
we use the factorial cumulants
\begin{equation}\label{eq:cum}
 \mu=\EE Z,\qquad \alpha=\Var Z-\mu,\qquad
 6\beta=\EE (Z)_3-3\mu\EE (Z)_2+2\mu^3.
\end{equation}
All estimates are uniform in this band, with constants allowed to depend
on \(C\) and on fixed error margins. An equivalent with varying parameters
means that the ratio tends to one uniformly.

For measures on \(\{0,1,\dots\}\) multiplication denotes convolution.
Let \(\Delta=\delta_1-\delta_0\), let \(\Exp\) denote the convolution
exponential and put
\[
 \Pi_t=\Exp(t\Delta),\qquad D_j(t)=\Pi_t*\delt{j},\qquad
 \|\nu\|_1=\sum_{k\ge0}|\nu\{k\}|.
\]
For \(t\ge0\), \(\Pi_t\) is Poisson. Total variation distance between
probability laws is half the norm of their difference.
Our two references are
\[
   Q_{\mu,\alpha}=\po+\tfrac{\alpha}{2}D_2(\mu),
   \qquad
   \cH_{\mu,\alpha}=\Exp(\mu\Delta+\tfrac{\alpha}{2}\delt{2}).
\]
The second is the classical Hermite law \cite{Kemp}, the law of \(U+2V\)
for independent Poisson variables of means \(\mu-\alpha,\alpha/2\).
Both references are probabilities for all sufficiently large \(N\)
by \cite[Theorem 1.1 and Corollary 8.4]{PoulyP1}.

\subsection{The signed errors}

The pair calculation of \cite[Theorem 3.1]{PoulyP1} gives, with
\(s=L\bmod3\),
\begin{equation}\label{eq:alpha}
 \mu=\lambda+O_\eps(N^{-1+\eps}),\qquad
 \alpha\sim\frac{s+2}{18\cdot2^{s/3}}\lambda^{5/3}L N^{-2/3}.
\end{equation}
Here the mean estimate is from Theorem 1.1 of the same work.
The next coefficient involves a different period.

\begin{thm}\label{th:main}
For \(r=L\bmod30\) there are explicit positive constants \(C_r\),
given by \eqref{eq:residue}, with \(C_0=1/540\), such that
\begin{equation}\label{eq:beta}
 \beta=C_r L^2\lambda^{71/30}N^{-41/30}\big(1+O_C(1/L)\big).
\end{equation}
For every \(\eps>0\),
\begin{equation}\label{eq:expansion}
 \left\|\Law(Z)-Q_{\mu,\alpha}
     -\frac{\alpha^2}{8}D_4(\mu)-\beta D_3(\mu)\right\|_1
           \ll_\eps \err .
\end{equation}
The coefficient \(\beta\) in \eqref{eq:expansion} can be replaced
by the explicit sum over twelve rational triples in \eqref{eq:box}.
\end{thm}

Since \(\alpha^3=O_\eps(N^{-2+\eps})\), the fourth difference in
\eqref{eq:expansion} is already present in the Hermite law. Also,
\(\beta=o(\alpha^2)\). The norms \(\|D_j(t)\|_1\) are continuous
and bounded away from zero for \(t\) in a compact interval, as is
seen by looking at the atom at zero. This proves the two equivalents
below, including the first one with its smaller error term.

\begin{cor}\label{cor:hermite}
For the exact parameters in \eqref{eq:cum},
\begin{align}
  \dTV(\Law(Z),\cH_{\mu,\alpha})
     &=\frac{\beta}{2}\|D_3(\mu)\|_1+O_\eps(\err),\label{eq:htv}\\
  \dTV(\Law(Z),Q_{\mu,\alpha})
     &\sim\frac{\alpha^2}{16}\|D_4(\mu)\|_1.\label{eq:qtv}
\end{align}
Put \(\gamma_0=2-\tfrac23\log 2=1.5379\ldots\), with natural logarithm.
The law of \(U_1+2U_2+3U_3\) for independent Poisson variables with means
\[
        \mu-\alpha+3\beta,\qquad\alpha/2-3\beta,\qquad \beta
\]
has distance \(O_\eps(N^{-\gamma_0+\eps})\) from \(\Law(Z)\).
\end{cor}

Indeed the three means are eventually positive. The convolution
exponent is \(\mu\Delta+(\alpha/2)\delt2+\beta\delt3\). All further
terms in its expansion around \(\po\) cost
\(O(\alpha^3+\alpha\beta+\beta^2)\).
This proves the claim at precision \(O_\eps(\err)\). The improved
bound with \(\gamma_0>3/2\) will follow from
Theorem~\ref{th:field}. It uses the exact \(\beta\).
We do not claim a matching lower bound for this scalar three-jump law.

\subsection{An example and the source of the square of the length}

Take \(N=2^L\), \(30\mid L\). Then \(6\beta\sim L^2 N^{-41/30}/90\).
At \(\mu=1\), the negative atoms of \(D_3(1)\) occur at \(0,2,3,4\),
those of \(D_4(1)\) at \(1,4,5\). This follows by expanding the
differences of \(e^{-1}/k!\) and checking their degree-three and
degree-four factors. Their norms are \(53/(12e)\) and \(227/(30e)\).
Thus in this example
\begin{equation}\label{eq:example}
 \dTV(\Law(Z),\cH_{\mu,\alpha})
     \sim \frac{53}{12960e}L^2 N^{-41/30},\qquad
 \dTV(\Law(Z),Q_{\mu,\alpha})
     \sim \frac{227}{38880e}L^2 N^{-4/3}.
\end{equation}

Why does \(L^2\) enter the first equivalent? Consider three starts
\(10t,12t,15t\), as in \cite[Proposition T10.4]{PoulyP1}.
Multiply every integer in the three windows by \(6,5,4\), respectively.
A common multiplier preserves the event in a window, since it
multiplies every sign there by the same sign. The three progressions
now have a common first run position \(60t\). A coincidence of two
interior positions saves one sign condition. A coincidence of a
predecessor with an interior position can instead make the starts
incompatible.

Move the normalized predecessors to \(U,V,W\), respectively. If
\[
                  0<V-U<L,\qquad 0<W-V<L ,
\]
the three real intervals of lengths \(6L,5L,4L\) remain nested.
The number of coincidences changes by only a bounded amount. The two
displacements are free on intervals of length \(L\), subject to
residue conditions on the predecessors. The single family with
starts \(10t,12t,15t\) sees the right power of \(N\), but only one
choice of displacements. Section~\ref{sec:profiles} sums all those
choices, including the restrictions on the signs.

\subsection{Earlier results and the proof}

For consecutive values with a fixed word length,
\cite[Lemma 3.1 and Proposition 6.3]{Najnudel} gives the valuation
criterion for uniformity and independence and almost-sure
frequencies of words. The Poisson approximation for the sign-resolved field and the
\(2:3\) interaction occur in \cite[Theorem 1.1 and (3.22)]{PoulyRuns}.
For the scalar count above, \cite[Theorems 1.1 and 3.3]{PoulyP1}
establishes the powers \(4/3\) for the quadratic remainder and
\(41/30\) for the third factorial cumulant, with arbitrary fixed power
margins. Corollary 8.4 there gives an upper bound of
\(O_\eps(N^{-4/3+\eps})\) for the Hermite error. We use both the main
text and the technical companion of that work. Numbers beginning with
T refer to its companion. The rational overlap inequality, the
\(10:12:15\) example, the method of stopping an expansion and the
arithmetic inputs stated below are due to that work.
Its Section 9.4 asks for the two equivalents, the full third
cumulant asymptotic and optimization over Poisson means.
We address these questions and improve the bound after the
exact cubic correction.

The use of a quadratic correction goes back at least to work on
dissociated variables \cite{BE}. For Poisson--Charlier expansions
and factorial cumulants see \cite[\S\S5, 8.1]{BKN}. In a setting
of local dependence, \v{C}ekanavi\v{c}ius and Vellaisamy
\cite[Theorems 3.1--3.2, (3.5)--(3.7) in the journal]{CV}
distinguish the quadratic and exponential references, including
a cubic correction to the latter. See also their lower bounds
in the Kolmogorov metric \cite[Theorem 2.1, (2.3)--(2.4)]{CVL}.
Here the prime signs link widely separated windows. Moreover
\(\mu\) remains bounded, whereas the variation equivalent in
\cite[Theorem 3.11]{CDMN} uses a diverging parameter. The choice
of Poisson mean in total variation has also been studied for
Poisson mixtures \cite{AL}. We optimize three families for the
multiplicative count, retaining both arithmetic corrections
that appear in \eqref{eq:expansion}.

The two largest contributions after the pair correction have different
origins. Two pairs with their spans in direct sum give the fourth
difference at scale \(\alpha^2\). The third difference depends on
three windows in one family. To separate them we group all the
windows with many exact matches of their values up to rational scaling.
Within each group we count distinct positions by the reduced
denominators of the grid points. Between groups, a large intersection
of spans forces a centre to belong to a small deterministic set. This
separation works at every fixed order. A bound on congruence
conditions, uniform over the remaining orders, then allows us to
stop the expansion by rank alone.

Section~\ref{sec:spaces} states the result for all start positions.
It permits different prescribed words, each taken with its sign
reversal, subject to local exclusion. Sections~\ref{sec:geom}
and~\ref{sec:links} give the grouping and the rank bounds.
Sections~\ref{sec:ext} and~\ref{sec:profiles} handle centring
and the exact third coefficient. The uniform estimate in
Section~\ref{sec:tail} leads to the expansion in
Section~\ref{sec:law}. In Section~\ref{sec:fourth} we condition on starts in a fixed
rational configuration. Averaging over its translations gives an
estimate on the entire remaining field, which we use to detect
an interaction at four positions missed by the expansion.
For alternating runs (Section~\ref{sec:alternate}) the first
surviving pair ratio is \(3:5\), and the scale of the Poisson
distance changes to \(L N^{-4/5}\).
Section~\ref{sec:fit} optimizes the parameters of the three simpler
references over their full ranges. At \(N=2^L\), the best Poisson
distance is asymptotic to \(\alpha/(2e)\), compared with
\(3\alpha/(4e)\) at the exact mean.

%% file: spaces.tex
\section{Which windows are linked?}\label{sec:spaces}

The counting argument can keep the locations of the starts. It
also permits a change of the word provided that nearby occurrences
exclude one another. We give the scope of both extensions before
turning to the estimates.

\subsection{Prescribed words}

For each \(x\in I_N\) fix a deterministic word
\(b_x=(b_{x,0},\ldots,b_{x,L})\in\{-1,1\}^{B}\). In
Sections~\ref{sec:spaces}--\ref{sec:law} write \(J_x\) for
the indicator of
\[
           (f(x-1+i))_{0\le i\le L}\in\{b_x,-b_x\}.
\]
Assume the exclusion
\begin{equation}\label{eq:exclusion}
    \PP(J_x=J_y=1)=0\qquad(0<|x-y|<L).
\end{equation}
The constant runs of Section~\ref{sec:open} use
\(b_x=(-1,1,\dots,1)\). For an alternating run the predecessor
equals the first sign and all subsequent signs alternate. This
gives \(b_{x,0}=1,\ b_{x,i}=(-1)^{i-1}\) for \(i\ge1\).
Both examples satisfy \eqref{eq:exclusion}. The parameters in
\eqref{eq:cum} always refer to the events being considered.
The pair equivalent \eqref{eq:alpha} and the residue formula
\eqref{eq:beta} refer specifically to constant runs.

For a positive integer \(n\), let \(v(n)=(v_\ell(n)\bmod2)_\ell\) in
the direct sum of copies of \(\F_2\) indexed by the primes. For a finite
set \(V\) of positive integers put
\[
 S(V)=\left\{\sum_{n\in A}v(n):A\subseteq V,\ |A|\ \text{even}\right\},
 \qquad V_x=\{x-1,\dots,x+L-1\},\qquad S_x=S(V_x).
\]
The condition \(J_x=1\) prescribes the signs of all these even products.
Discard the starts with \(p_x=\PP(J_x=1)=0\), which cannot contribute
to \(Z\), keeping their coordinates equal to zero when discussing the
whole field. Sets of starts in probabilistic sums below consist of
distinct remaining starts. When we sum over positions specified
geometrically, we extend \(q(I)\) and \(c(I)\) by zero if any
marginal vanishes. Lemma T1.18 of \cite{PoulyP1} bounds the
dimension of the local even kernel by one throughout the band.
Thus for every consistent prescription, as in (2.1) there,
\[
    d_x=\dim S_x\in\{L-1,L\},\qquad p_x=2^{-d_x}\le2p.
\]
Write \(p_I=\prod_{x\in I}p_x\), \(S_I=\sum_{x\in I}S_x\) and
\begin{align*}
 \rho(I)&=\sum_{x\in I}d_x-\dim S_I,&
 q(I)&=\EE\prod_{x\in I}J_x,&
 c(I)&=\EE\prod_{x\in I}(J_x-p_x).
\end{align*}
A set is \emph{compatible} if \(q(I)>0\). Then \(q(I)=p_I2^{\rho(I)}\).
Indeed the joint prescription imposes \(\dim S_I\) independent linear
conditions over \(\F_2\). By \eqref{eq:exclusion}, compatible distinct starts have distance
at least \(L\). The freedom to reverse the entire word matters.
A single specified orientation would impose odd as well as even
selections.

\subsection{Direct sums and centring}

The space of relations is
\[
 K(I)=\ker\left(\bigoplus_{x\in I} S_x\longrightarrow S_I,\quad
                       (s_x)\longmapsto\sum_x s_x\right).
\]
Its dimension is \(\rho(I)\). Call a family \emph{direct} if \(K(I)=0\)
and \emph{primitive} if it is not direct but each proper subfamily is.
It is \emph{connected} if no partition into two nonempty parts has
disjoint spans, where disjoint means intersecting only at zero.

For a prescribed linear sign \(\eta_x:S_x\to\{\pm1\}\) and the
character \(\chi_s\) on the prime signs, write
\(J_x=p_x\sum_{s\in S_x}\eta_x(s)\chi_s\). Taking expectations gives
\begin{equation}\label{eq:fourier}
 c(I)=p_I\!\!\sum_{\substack{s\in K(I)\\s_x\ne0\ (x\in I)}}
                    \prod_{x\in I}\eta_x(s_x),\qquad
 q(I)=\sum_{J\subseteq I}c(J)p_{I\setminus J}.
\end{equation}
We take \(c(\varnothing)=1\). On a compatible family every product in
the first sum equals one, by evaluating at any joint solution. Thus
\(0\le c(I)\le q(I)\). For a dependent pair \(e\),
\[
             |c(e)|\ge p_e,\qquad q(e)\le2|c(e)|.
\]
For an incompatible pair the first inequality is equality.

Every family splits uniquely into connected components with spans in
direct sum. In fact a partition has this property precisely when each
relation belongs to the kernel after restriction to each part. This
criterion is stable under common refinement. The finest direct partition
therefore exists and its parts are connected. Formula \eqref{eq:fourier}
factors over those parts. In particular a singleton part forces
\(c(I)=0\). There need not be a single
relation with nonzero projection in every window of a connected
family. Indeed three copies of a binary line are connected, but the
sum of three nonzero vectors on that line is nonzero.
We use such relations only where
their existence follows from minimality or from \(c(I)\ne0\).

\subsection{A signed approximation preserving the sites}

In the convolution algebra on \(\Z_{\ge0}^{I_N}\) put
\(\Delta_x=\delta_{\mathbf e_x}-\delta_{\mathbf0}\), with \(\mathbf e_x\)
the unit vector at \(x\), and \(\Delta_I=\mathop{*}_{x\in I}\Delta_x\).
Define
\begin{align*}
 M_1&=\sum_x p_x\Delta_x,\qquad
 M_2=\sum_{|e|=2}c(e)\Delta_e
                   -\tfrac12\sum_x p_x^2\Delta_x^{*2},\\
 M_3&=\sum_{|T|=3}c(T)\Delta_T
 -\sum_{e=\{x,y\}}c(e)\Delta_e*(p_x\Delta_x+p_y\Delta_y)
 +\tfrac13\sum_xp_x^3\Delta_x^{*3}.
\end{align*}
These are the terms of degrees one to three in the formal logarithm
of the generating function in the differences \(\Delta_x\).
For instance, the diagonal subtraction in \(M_2\) remembers that one
site cannot hold two starts.

\begin{thm}\label{th:field}
Uniformly over the words satisfying \eqref{eq:exclusion}, for
\(\gamma=\gamma_0=2-\tfrac23\log 2\),
\begin{equation}\label{eq:field}
  \left\|\Law((J_x)_{x\in I_N})-\Exp(M_1+M_2+M_3)\right\|_1
                                               \ll_\eps\exacterr .
\end{equation}
For their scalar count the corresponding bound is
\begin{equation}\label{eq:scalar}
 \|\Law(Z)-\Exp(\mu\Delta+(\alpha/2)\delt2+\beta\delt3)\|_1
                                               \ll_\eps\exacterr .
\end{equation}
Both conclusions hold with \(\gamma=2\) under
Hypothesis~\ref{hyp:rad} below.
Replacing \(M_3\) in \eqref{eq:field} by the explicit measure in
\eqref{eq:boxfield} gives error \(O_\eps(\err)\) unconditionally.
For the scalar count, \eqref{eq:expansion} holds with its own
parameters \eqref{eq:cum}.
\end{thm}

The exponential in \eqref{eq:field} is a signed measure of total
mass one. The bound holds after any deterministic map of the sites
by contraction of the \(\ell^1\) norm. For example, one can count
starts separately in several possibly overlapping subintervals.

\begin{hyp}\label{hyp:rad}
For any fixed \(D>1\), every interval of length \(DB\) in
\([N/D,DN]\) contains at most two integers \(n\) with
\(\rad(n)\le N^{3/5}\), for all sufficiently large \(N\).
Here \(\rad\) is the product of the distinct primes dividing \(n\).
\end{hyp}
This hypothesis is used only for the improvement to \(\gamma=2\).
It follows from the moving binary forms inequality in the preprint
\cite[Theorem B]{OAabc}, if one assumes that estimate over
\(\Q\) in degree four. Indeed for three distinct values \(x+h_i\)
in such an interval take its least selected value as \(x\) and use
\(F=Y\prod_{i=1}^3(X+h_iY)\) at \((x:1)\). This squarefree form is
primitive and has logarithmic height \(O_D(\log B)\). The counting
function in that inequality is exactly
\(\log\rad(\prod_i(x+h_i))\). With its parameter \(\eta=1/10\)
one obtains a lower bound \((19/10)\log N-O_D(\log B)\),
contradicting the upper bound \((9/5)\log N\). We keep this use of
the preprint separate. In statements using \(\gamma\) below, its
default value is \(\gamma_0\), and its value is two if
Hypothesis~\ref{hyp:rad} is imposed.

\subsection{A count with fixed sources}\label{sec:inputs}

A block is a set \(V\) of distinct integers in an interval of
width \(O(B)\) with centre comparable to \(N\).
Its effective space is \(S(V)\). We will use the following count
of \cite[Theorem T6.1]{PoulyP1}. Given a fixed number of source
blocks, the number of lists of \(h\) distinct new centres for which
a nonzero class from each of the new effective spaces has sum in
the span of the source values is
\begin{equation}\label{eq:half}
                        O_{h,\eps}(N^{h/2+\eps}).
\end{equation}
Here \(h\) is fixed. The sources may overlap or be dependent.
Their span may include individual values. All constants may depend
on the fixed bounds for the widths and the centre ranges. The count
also holds if each entire enclosing interval is used in place of its
block, so specifying a subset of its values is harmless.

For later use let \(W\) be a subspace of the span of the
source values. Call a list of new spaces \emph{active relative to}
\(W\) if for each new space there is a relation modulo \(W\)
with nonzero projection on it. The relations can vary with the
space. Such lists also satisfy \eqref{eq:half}. Choose any relation
and expose all the blocks on its nonzero support using \eqref{eq:half}.
Move them to the sources. The remaining spaces are still active
relative to the enlarged source span. Iterate, dividing the margin
between at most \(h\) steps. There are boundedly many orders and
support patterns. In particular connected families of \(h\ge2\)
windows satisfy the bound, as in \cite[Corollary T6.2]{PoulyP1}.

We can also compress several windows into one block. For every
positive integer \(b\), \(S(bV)=S(V)\), since an even selection
adds an even multiple of \(v(b)\). Hence
\begin{equation}\label{eq:compression}
      \sum_i S(V_i)\ \subseteq\
                  S\left(\bigcup_i b_i V_i\right).
\end{equation}
Coincident values cancel in pairs when forming a selection. The
inclusion does not require independence of the normalized values.
If the \(b_i\) are fixed and the union has diameter \(O(B)\), this
gives one block. There are \(B^{O(1)}\) choices of offsets from
its centre, which with the multipliers recover the original windows.
To ensure distinct centres when using \eqref{eq:half}, one may
further multiply entire new blocks by fixed positive integers
placing their centres in disjoint ranges. This preserves even spaces,
the bound on the number of offset choices and the fixed size
conditions in \eqref{eq:half}. Throughout the proof, logarithmic
factors and \(N^{o(1)}\) losses are absorbed by reducing the
internal fixed margins.

%% file: geometry.tex
\section{Grouping the windows}\label{sec:geom}

A common large prime can force a match of offsets in two windows.
Many literal matches at the same ratio can be treated together,
by scaling the windows into one block. The following argument
bounds the interaction \emph{between} the resulting groups.

\subsection{When a large projection determines a small set of centres}

For \(H\ge B\), write \(K_H(n)\) for the product of the primes
larger than \(H\) occurring to odd exponent in \(n\). A physical
relation on a list of blocks selects an even set of values from
each block, with square total product. Different blocks have
separate coordinates even when their values agree. A position is
active on a space of such relations if its coordinate form is
nonzero.

\begin{lem}\label{lem:anchor}
Consider a fixed number \(r\ge2\) of blocks, and a binary space of
physical relations on them. Suppose the projection onto one block,
the anchor, has dimension at least \(\eta L\), with \(\eta>0\)
fixed. Between the anchor and each other block suppose that no two
distinct pairs of active positions have the same ratio of values.

For every fixed \(\eps>0\) the anchor centre lies in a
deterministic set of size \(O_\eps(N^\eps)\), independent of the
other centres and of the relation space. Under
Hypothesis~\ref{hyp:rad} there is no such configuration for
sufficiently large \(N\).
\end{lem}
\begin{proof}
We use the anchored argument of \cite[\S T7.1, pp.~41--43]{PoulyP1}.
We give the details for an individual projection and unequal
logarithmic widths. Restrict to a complement of the kernel of this
projection. The projection is now injective. For \(n=O(B)\)
positions in all, the disjoint recovery lemma
\cite[Lemma T4.1]{PoulyP1} with \(d=r-1\) gives a subspace \(M\)
at cost at most \(2nt^{-1/d}\) dimensions. Take \(t\) fixed
sufficiently large that \(\dim M\ge\eta L/2\).
Every nonzero coordinate form on \(M\) occurs at most \(t-1\)
times. A given nonzero form has at most \(j!t^{j-1}\)
representations by \(j\) distinct independent coordinate forms,
for \(1\le j\le d\). Activity can only decrease under restriction.

Fix \(H\) a constant multiple of \(B\) larger than every diameter.
Each prime \(\ell>H\) meets at most one position in each block.
If its valuation is odd at an active anchor position, its parity
row expresses that coordinate form as a sum of at most \(d\) other
forms. Take a minimal subrepresentation. Its forms are independent,
as otherwise a nonempty zero sum could be removed. Use their
actual positions, together with the anchor position, as a support
for \(\ell\). By the representation and multiplicity bounds, any
one anchor position belongs to at most
\(D_*=\sum_{j=1}^d j!t^{j-1}(t-1)^j\) chosen supports.

Group primes assigned to the same support into their product.
The products are pairwise coprime and each divides every value
in its support. Assign each product to one of the other blocks it
meets. Fix \(\tau>0\). For any such block with centre \(y\),
and anchor centre \(x\), a product exceeding \(N^\tau\) divides
\(x+i,y+j\) at some offsets of size \(O(B)\).
No line through \((-x,-y)\) contains two distinct such offset
pairs, by the ratio assumption. By
\cite[Lemma T7.3]{PoulyP1}, there are \(o(B)\) such products
including multiplicities at a point. Summing over the other blocks
still gives \(o(B)\).

Require the anchor positions touched by these large products to
be zero. Each product touches just one, so at least \(\eta L/3\)
dimensions remain, with injective anchor projection. At least
that many anchor positions are still active. Every such position
\(n\) was active on \(M\), and all its prime factors above \(H\)
of odd exponent were assigned to products of size at most \(N^\tau\).
Consequently \(K_H(n)\le N^{D_*\tau}\).
The set of centres containing two distinct values with product of
their kernels at most \(N^{2D_*\tau}\) has size
\(O_{\eps'}(N^{2D_*\tau+\eps'})\), by \cite[Lemma T6.4]{PoulyP1}.
This set depends only on the width and height bounds, \(H\) and
the exponent. Choosing \(\tau,\eps'\) after \(D_*\) proves the count.

For the conditional assertion take \(D_*\tau<1/20\).
In the anchor the sum over its values \(n\) of
\(\sum_{\ell\le H,\ \ell\mid n}\log\ell\) is
\[
  \ll \sum_{\ell\le H,\ \ell\ {\rm prime}}(1+B/\ell)\log\ell
            \ll B\log B .
\]
Thus all but \(o(L)\) values have small-prime product at most
\(N^{1/20}\). At the resulting active positions the full
odd-exponent kernel is at most \(N^{1/10}\). Its product with
\(n\) bounds \(\rad(n)^2\) from above. This gives at least three
values of radical at most \(N^{3/5}\), a contradiction.
\end{proof}

A variant with one new window and fixed sources will be useful.
For \(W\) in the sum of their even spaces, the number of \(z\)
with \(\dim(S_z\cap W)\ge\eta L\) is \(O_\eps(N^\eps)\).
This is also \cite[Proposition T4.2]{PoulyP1} for original
sources. Choose linear sections to lift the intersection to
physical relations. Two matches at the same ratio with one
fixed source determine \(z\) on specifying the four offsets.
Otherwise apply Lemma~\ref{lem:anchor}. It follows that
\begin{equation}\label{eq:propagation}
 \sum_{z\notin J}q(J\cup\{z\})\ll_\eps N^\eps q(J)
\end{equation}
uniformly over sets \(J\) of fixed size. For small intersections
the conditional weight is at most \(2p2^{\eta L}\), and for large
ones it is at most one. Choose \(\eta\) small. This is the
propagation estimate of \cite[Proposition T4.3]{PoulyP1}.

\subsection{The rank of a family of groups}

Fix \(r\ge2\) and a small fixed \(\theta>0\). In a compatible set
of \(r\) distinct starts join two windows if some ratio of their
true values occurs in at least \(\theta L\) pairs of positions.
Take the graph components as groups. These groups are defined by
positions alone. They can differ from the connected components of
Section~\ref{sec:spaces}, defined by the spaces.

A reduced ratio \(a:b\) has at most \(L/\max(a,b)+1\) matches.
Thus each edge has bounded height \(\max(a,b)\). Propagate the
ratios along a spanning tree in each group \(g\). With a common
factor removed, the slopes are positive integers \(u_i\) of
bounded size with gcd one, one for each window in the group. In
fact \(x_i/u_i\) differ by \(O_{r,\theta}(B)\), since one match
along an edge suffices for this estimate. Other edges must have
the resulting ratios by separation of fractions of bounded height.
With \(m=\lcm_i u_i\), the sets \((m/u_i)V_{x_i}\) therefore give
one block \(U_g\) of width \(O_{r,\theta}(B)\). By
\eqref{eq:compression},
\[
 W_g=\sum_{i\in g} S_{x_i}\subseteq S(U_g),\qquad
            \dim W_g\ge |U_g|-o(L).
\]
For the rank bound apply \cite[Lemma T1.3]{PoulyP1} to the enclosing
interval. All but \(O_{r,\theta}(B/\log B)\) distinct values have
an odd valuation at a prime larger than its diameter, a private
coordinate. Restricting to even selections in the individual
windows loses at most \(r\) dimensions.

Put
\[
 t_g=\dim\Big(W_g\cap\sum_{f\ne g}W_f\Big),\qquad
 \xi=4r^2\theta .
\]
Call a group large in projection when \(t_g>\xi L\). Write
\(\cG\) for the collection of these groups, and let \(h\) be the
number of others.

\begin{lem}\label{lem:groups}
For fixed \(r,\theta\) the centres of the groups in \(\cG\)
have \(O_\eps(N^\eps)\) simultaneous choices. Under
Hypothesis~\ref{hyp:rad}, \(\cG\) is empty for large \(N\).
If the original family \(I\) is connected and there are at least
two groups, the number of choices of all centres and offsets with
these specifications is \(O_\eps(N^{h/2+\eps})\). Moreover
\begin{equation}\label{eq:rankgroups}
 \dim S_I\ \ge\ \dim\sum_{g\in\cG}W_g+
               \sum_{g\notin\cG}(|U_g|-\xi L)-o(L).
\end{equation}
\end{lem}
\begin{proof}
For each \(g\in\cG\) lift its intersection with the sum of the
other spaces linearly to physical relations on the \(U_f\).
The projection on \(U_g\) has dimension \(t_g\). Between any two
compressed blocks there is at most one ratio of actual values
repeated at least twice. Indeed the reduced numerator and
denominator of any repeated ratio are \(O_{r,\theta}(B)\), by
subtraction. All such ratios between the two blocks differ by
\(O_{r,\theta}(B/N)\), proving uniqueness for large \(N\).

Each match in that ratio comes from a pair of original windows
in different groups, at a ratio determined by the two multipliers.
For each original pair there are fewer than \(\theta L\) such
matches, or the windows would have been joined. Over all pairs of
groups the total is at most \(\binom r2\theta L\). Impose zero on
both positions of every such match. The surviving projection has
dimension at least \(\xi L-2\binom r2\theta L\). Apply
Lemma~\ref{lem:anchor} to each designated group. Its deterministic
set does not require the other centres to be fixed, so the bounds
multiply, with the margin divided among groups. The conditional
assertion follows at the same step.

Connectedness implies that the spaces of the remaining groups are
active relative to the sum of the designated ones. Indeed the
partition separating one group has a nonzero intersection of spans.
Use \eqref{eq:half} for the \(h\) blocks and the enlargement
\(W_g\subseteq S(U_g)\). The fixed number of grouping patterns
and slope choices, and \(B^{O(1)}\) realizations per centre, give
the asserted count. For the last bound start with the sum over
\(\cG\) and add the other groups successively. Each addition
loses at most \(t_g\le\xi L\).
\end{proof}

\subsection{Consequences for pairs}\label{sec:pairs}

Use \(e=\{x,y\}\) for a pair, \(x<y\), and
\(d_{xy}=\dim(S_x\cap S_y)\). Call a pair aligned if
\begin{equation}\label{eq:align}
            |bx-ay|\le(a+b)B,\qquad
              1\le a\le b\le B^3,\quad\gcd(a,b)=1 .
\end{equation}
This convention is that of \cite[(T8.3)]{PoulyP1}. A repeated
ratio on the two windows implies this condition. The ratio in
\eqref{eq:align} is unique for large \(N\) by rational separation.
We call \(a:b\) its channel and \(b\) its height. An interior
channel has \(b/2<a<b\), hence \(b\ge3\). Other possibilities are
\(a=b=1\) and the endpoint \(1:2\). The latter has \(O(B^2)\)
pairs near the two ends of the band.

We will use the pointwise rank estimates of \cite{PoulyP1},
Lemma T1.9 and Theorem T8.6. For the latter, the degree-uniform
point count in \cite[Theorem 2, (27)]{BCN} is important since
the degree of the auxiliary curve grows with \(B\).
For distinct compatible starts,
uniformly with \(l\) the number of literal matches at the indicated
ratio in the first case,
\begin{equation}\label{eq:pairrank}
 d_{xy}\le
 \begin{cases}
  l+o(L)\le L/b+o(L)&\text{if aligned},\\
  (\tfrac23\log 2+o(1))L &\text{otherwise}.
 \end{cases}
\end{equation}
At slope one, compatibility gives \(l\le1\), including contact at
distance \(L\). The contact case also follows directly by applying
the private-coordinate argument to the union of the two windows.
In particular \(q(e)\le N^{-3/2+o(1)}\).
For two windows in different groups, the first case gives at most
\(\theta L+o(L)\). Thus two different groups always give
\begin{equation}\label{eq:twogroups}
               \dim(W_g+W_f)\ge(\gamma_0-o(1))L
\end{equation}
when \(\theta<1/4\).

For fixed \(H_0\ge3\), let \(\mathcal E_{H_0}\) consist of all
dependent pairs in the interior channels of heights at most \(H_0\).
Write \(A_j=\sum_{|I|=j}|c(I)|\). Then
\begin{align}
  A_2&\ll_\eps N^{-2/3+\eps},&
 \sum_{e\notin\mathcal E_{H_0}}|c(e)|
      &\ll_{H_0,\eps} N^{-1+1/(H_0+1)+\eps},\label{eq:A}\\
 \sup_x\sum_{y\ne x}|c(\{x,y\})|&\ll_\eps N^{-3/2+\eps},&
 |c(e)|&\le N^{-5/3+o(1)}\quad(e\in\mathcal E_{H_0}).
                                                  \label{eq:exceptions}
\end{align}
For the first line follow the pair partition of
\cite[Lemma T9.4]{PoulyP1}. The count \eqref{eq:half} gives
\(O_\eps(N^{1+\eps})\) dependent pairs. Incompatible ones cost
\(p_e\) each. For nonaligned pairs of rank below \(\eta L\), use
\(p_e2^{\eta L}\), and at higher rank apply
Lemma~\ref{lem:anchor} to both windows to get \(O_\eps(N^\eps)\)
choices. Thus their total is \(O_\eps(N^{-1+\eps})\) upon taking
\(\eta\) small. Equal slopes and endpoints satisfy the same bound
by \eqref{eq:pairrank} and the endpoint count. For the remaining
aligned pairs use \eqref{eq:pairrank} at \(b\ge3\) or
\(b\ge H_0+1\), respectively.
For fixed \(x\), \eqref{eq:half} gives \(O_\eps(N^{1/2+\eps})\)
dependent partners. For rank at least \(\eta L\) the fixed-source
argument preceding \eqref{eq:propagation} leaves \(O_\eps(N^\eps)\)
partners, each of cost at most \(N^{-3/2+o(1)}\). At smaller rank
use \(p_e2^{\eta L}\) and take \(\eta\) sufficiently small.

%% file: links.tex
\section{How many distinct positions survive?}\label{sec:links}

Within one group there is a direct way to count the positions used
at least once. Rationals of a given reduced denominator belong to
exactly the grids whose slopes are multiples of that denominator.
This observation also handles repeated slopes.

\subsection{The covering bound}

Use distinct positive integer slopes \(u_1<\cdots<u_j\) with
multiplicities \(m_1,\ldots,m_j\), common gcd one. They have
bounded size for fixed \(r,\theta\). The extreme ratio is at most
two for large \(N\) by the band condition and rational separation.
At equality the smallest and largest starts are within \(O(B)\)
of the respective endpoints and there are only \(B^{O(1)}\)
placements of the group.

Divide all positions in \(U_g\) by the least common multiple of
the slopes. A window of slope \(u\) is now the grid
\(u^{-1}\Z\) on an interval of length \(L/u\). Intervals of the
same slope have disjoint interiors by compatibility. Write
\(\varphi\) for Euler's totient. With the maximum of an empty
set taken as zero, put
\begin{equation}\label{eq:coverE}
    E=\sum_{d\ge1}\varphi(d)\max_{i:\,d\mid u_i}\frac{m_i}{u_i}.
   \qquad\text{Then}\qquad |U_g|\ge LE-O_{r,\theta}(1).
\end{equation}
Indeed, points of reduced denominator \(d\) have density
\(\varphi(d)\) on the real line. The error on a single interval
is \(O(\varphi(d))\) by periodicity. The length of the union over
eligible windows is at least the largest total length at one
slope. There are boundedly many intervals and denominators.
The bound applies to any subcollection of the windows, also
after removing a common factor from its slopes. Such a removal
rescales the common parameter without changing the count.

Call \(\sum_i m_i-E\) the loss. It can be computed without
totients by inclusion and exclusion over the distinct slopes,
using \(\sum_{d\mid n}\varphi(d)=n\). Each subset \(A\) of
at least two distinct slopes contributes
\begin{equation}\label{eq:loss}
       (-1)^{|A|}\gcd(u_i:i\in A)
                       \min_{i\in A}\frac{m_i}{u_i}
\end{equation}
where we have indexed \(A\) by the slopes' indices.
Equivalently, rescale lengths by \(1/L\) and realize the
covering number \(E\) in a continuous model. At each slope
\(u_i\) place \(m_i\) consecutive intervals of length \(1/u_i\)
starting at zero. On a separate copy of the real line for each
\(d\), use measure \(\varphi(d)\) times length and retain the
intervals with \(d\mid u_i\). Their union has measure summing to
\(E\) across the copies. Each individual window has measure one.
This model realizes the lower bound on union length simultaneously
for all \(d\).

\subsection{The three-window list}\label{sec:list}

Two windows have \(E\ge3/2\), since distinct slopes have loss
at most \(1/2\) and equal slopes have none. Three windows have
\(E\ge2\). For two distinct slopes \(a<b\) in lowest terms with
one repeated, the loss is at most \(1/a\), at most \(1/2\)
if \(b<2a\). With three distinct slopes use
\(u<v<w\le2u\), \(\gcd(u,v,w)=1\). Their loss is
\begin{equation}\label{eq:D}
       D(u,v,w)=\frac{\gcd(u,v)}{v}
                     +\frac{\gcd(u,w)+\gcd(v,w)-1}{w}.
\end{equation}
This recovers \cite[(T10.1)]{PoulyP1} in the strict dyadic range.
At \(w=2u\) the extreme pair costs \(1/2\). If the two remaining
heights are at least four they cost at most \(1/2\) together.
Otherwise one height is three and the slopes are \(2,3,4\) or
\(3,4,6\), giving \(D\le1\) directly.

Let \(\cT\) consist of the primitive triples with \(w<2u\) with
\(D>1/2\). The complete list is
\begin{center}
\begin{tabular}{@{}cr@{\qquad\qquad}cr@{}}
\toprule
\((u,v,w)\)&\(D\)&\((u,v,w)\)&\(D\)\\
\midrule
\((10,12,15)\)&\(19/30\)&\((10,15,18)\)&\(5/9\)\\
\((8,9,12)\)&\(11/18\)&\((14,18,21)\)&\(34/63\)\\
\((12,15,20)\)&\(3/5\)&\((8,12,15)\)&\(8/15\)\\
\((6,8,9)\)&\(7/12\)&\((8,10,15)\)&\(8/15\)\\
\((12,14,21)\)&\(4/7\)&\((6,9,10)\)&\(8/15\)\\
\((9,10,15)\)&\(17/30\)&\((4,5,6)\)&\(8/15\)\\
\bottomrule
\end{tabular}
\end{center}
To verify the table, the three pairwise terms before the subtraction
of \(1/w\) are reciprocals of reduced heights at least three. At
least two heights are at most eleven, since \(1/3+2/12=1/2\).
They share a vertex. Write the two ratios of the other vertices to
this one in lowest terms, \(a/b,c/d\). All four entries are at most
eleven. Sorting \(ad,bd,bc\) and dividing by the common gcd recovers
the triple, so \(w\le121\). For completeness the entire enumeration
can thus be performed by looping over \(1\le u<v<w\le121\), retaining
\(w<2u\), \(\gcd(u,v,w)=1\) and
\[
        2\big(w\gcd(u,v)+v\gcd(u,w)+v\gcd(v,w)\big)>vw+2v .
\]
This also proves the gap between the maximum in
\cite[Lemma T10.1]{PoulyP1} and the second entry.

\subsection{Four windows}\label{sec:fourloss}

\begin{lem}\label{lem:four}
With four windows and extreme slope ratio strictly below two,
\(E\ge3\). Equality holds precisely for the four primitive slopes
\(8,10,12,15\).
\end{lem}
\begin{proof}
With at most two distinct slopes the loss is at most \(2/3\).
For multiplicities \(2,2\) this follows from height at least
three, and for \(3,1\) or \(1,3\) the singleton gives loss at
most \(1/2\) by \eqref{eq:loss}.

Use the continuous realization of \eqref{eq:coverE} for at least
three slopes. A point covered \(j\ge2\) times contributes \(j-1\)
to the loss. Summed over the four subtriples its contribution is
\(3j-4\), at least \(2(j-1)\) with strict inequality when \(j\ge3\).
A set of positive measure at denominator one is covered at least
three times, since each slope starts at zero. Thus if the four
windows lose at least one, some three lose strictly more than
\(1/2\). Their loss in the continuous realization is at most
the bound for that triple alone. The three slopes must be
distinct and, after reduction, form a triple in \(\cT\).

The fourth window contributes at least \(1-19/30=11/30\) to
the loss. If its slope is new, three pair heights at least nine
would allow only \(3/9\). It therefore suffices to add a multiple
of one of the three slopes by a reduced ratio of height at most
eight, including one. Here are the complete finite test and the
bounds it gives. Start with each \(u,v,w\) in the table, take
\(k\in\{u,v,w\}\), and for \(1\le a,b\le8\), \(\gcd(a,b)=1\),
\(b<2a<4b\), form
\[
                            bu,\ bv,\ bw,\ ak .
\]
Keep the lists with maximum strictly below twice the minimum.
Divide by the common gcd and sort. For each of the 294 resulting
multisets compute the sum \eqref{eq:loss} over its distinct slopes.
The largest values are
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
condition & maximum loss\\
\midrule
repeated slope & \(5/6\)\\
\(8,10,12,15\) & \(1\)\\
all other distinct slopes in this test & \(89/90\)\\
\bottomrule
\end{tabular}
\end{center}
For example, the last maximum occurs at \(36,40,45,60\).
The finite calculation uses only integers on multiplying
\eqref{eq:loss} by the product of the distinct slopes.
This proves the lemma.
\end{proof}

\subsection{Connected probabilities at fixed orders}\label{sec:fixed}

\begin{prop}\label{prop:fixed}
For each fixed \(r\ge4\),
\begin{equation}\label{eq:qfixed}
       \sum_{\substack{|I|=r\\I\ {\rm connected}}}
                    q(I)\ll_{r,\eps}\exacterr .
\end{equation}
For connected compatible triples with at least two groups the
sum of \(q(I)\) is \(O_\eps(\err)\), taking the grouping threshold
\(\theta\) sufficiently small in terms of \(\eps\).
\end{prop}
\begin{proof}
Only compatible families occur. Fix \(r\), take \(\theta>0\)
so small that \(r\xi=4r^3\theta<\eps/4\), and use a smaller
internal counting margin. With just one group and \(r\ge4\),
use Lemma~\ref{lem:four} on any four windows if the extreme
ratio is below two. There are \(NB^{O(1)}\) placements and
\(q(I)\le N^{-3+o(1)}\). At the endpoint ratio there are
\(B^{O(1)}\) placements and any three windows give
\(q(I)\le N^{-2+o(1)}\).

For at least two groups use Lemma~\ref{lem:groups}. An ordinary
group, meaning one outside \(\cG\), contributes at least the
following powers of \(N\) in savings, apart from \(\xi+o(1)\).
Here we subtract \(1/2\) for the count of its centre.
\[
 \begin{array}{c|ccc}
      \text{size} &1&2&\ge3\\ \hline
      \text{saving} &1/2&1&3/2
 \end{array}
\]
Indeed \eqref{eq:coverE} supplies the respective rank bounds
\(1,3/2,2\) in units of \(L\). If every group is ordinary, the
savings add up to at least two for \(r\ge4\), and to at least
\(3/2\) for \(r=3\). This finishes the conditional case as well.

Otherwise the centres in \(\cG\) have no power cost. If there are
two or more such groups, \eqref{eq:twogroups} gives a saving
\(\gamma_0-o(1)\) on their union. If there is exactly one, it
saves at least \(1-o(1)\) by a single window. There must then be
at least two ordinary groups, since in a family of two groups
both projections have the same dimension. This gives a saving of
two before the small losses. Summing and absorbing these losses
proves the bounds.
\end{proof}

%% file: extensions.tex
\section{Independent weights with fixed sources}\label{sec:ext}

The count \eqref{eq:half} is for each fixed size separately.
We need the sum over \emph{all} sizes once a prescribed number
of new windows participate in relations. We prove a conditional
version of the certificate estimates of \cite[\S T11, Lemmas T12.7
and T12.10]{PoulyP1}. The extra step is to remove all prime
divisors of the fixed sources in the definition of the kernel.
No congruences then have to be assigned to such sources.

\subsection{Certificates for arbitrarily many new windows}

Fix a bounded number of source blocks. Let \(P_0\) be the set
of prime divisors of all their values. A relation with sources
will mean a square product of the selected new values and some
source values. The new windows are original windows. For a fixed
even \(t\ge2\) take fixed \(A_0>2\), \(0<b<1\), \(1/2<\sigma<1\)
such that
\[
 A_0(1-\sigma)<1,\qquad
 \delta=(1-b)(1-\sigma),\qquad \zeta=t/A_0,\qquad \zeta+\delta<1.
\]
Write \(Y=(\log N)^{A_0}\). Mark a new window when one of its
values has kernel
\[
        K(n)=\prod_{\substack{\ell>Y,\ \ell\notin P_0\\
                              v_\ell(n)\ {\rm odd}}}\ell
                    \le N^b .
\]

\begin{lem}\label{lem:cert}
Suppose every unmarked window of a set \(U\) of new windows
has a relation with sources using at least \(t\) positions in
that window. The relation can vary from one window to another.
For fixed \(v>0\) and fixed \(s\), the sum over all such sets
satisfies
\begin{equation}\label{eq:cert}
    \sum_{|U|\ge s}v^{|U|}p_U
       \le N^{-tb+2t/A_0+o(1)}+N^{-s\delta/2+o(1)}
\end{equation}
uniformly in the sources.
\end{lem}
\begin{proof}
A value \(n\) factors as \(K(n)ca^2\), with \(c\) squarefree
supported on \(P_0\) and the primes up to \(Y\). By summing
\((3N/(kca^2))^\sigma\) over \(k\le N^b\), such \(c\) and all
\(a\), the number of marked centres is at most
\[
  O_\sigma\big(B N^{\sigma+b(1-\sigma)}\big)
  \exp\left(O_\sigma(Y^{1-\sigma})+|P_0|Y^{-\sigma}\right)
                 \le N^{1-\delta+o(1)} .
\]
Indeed \(|P_0|=O(B\log N)\) and \(A_0\sigma>1\).

Pick \(t\) of the selected positions in any unmarked window.
Their kernels are pairwise coprime since \(Y\) exceeds the
diameter. The product \(Q\) satisfies \(N^{tb}<Q\le(3N)^t\).
Each prime of \(Q\) must occur to odd exponent in some \emph{other
new} window. Assign it to such an occurrence. Write \(D_j\)
for the product assigned to receiver \(j\), allowing \(D_j=1\).
We call this a moderate certificate if every \(D_j\le N\).
Otherwise there is an edge from the chosen window to a receiver
assigned product greater than \(N\).

For \(h\) ordered new windows the anchor and its selected offsets
have at most \(hNB^t\) choices. Put
\(m=\lceil t\log(3N)/\log Y\rceil\).
There are at most \((hB)^m\) assignments. In the moderate case
the Chinese remainder theorem gives at most \(2N/D_j\) choices
for each receiver. Since \(\prod D_j=Q\), multiplication by
\((2vp)^h/h!\) and summation over \(h\) give the first bound of
\eqref{eq:cert}. In detail \(Np\) is bounded,
\(\sum_{h\ge1}z^h h^{m+1}/h!\le(m+1)!\exp(ez)\)
for \(z\ge0\), and
\[
                B^{t+m}(m+1)!=N^{2t/A_0+o(1)} .
\]
We have counted all sets with at least one moderate certificate.

For the other sets form a graph on all new centres, joining the
two ends of every possible edge just described. It has maximum
degree \(N^{\zeta+o(1)}\). Indeed, for a given anchor there are
at most \(B^t(B+1)^m\) choices of offsets and prime assignments
to one receiver, allowing unused primes. A modulus exceeding
\(N\) determines the receiver. Conversely, for a fixed receiver
there are at most \(R=\lceil B\log(3N)/\log Y\rceil\) available
primes. Choose up to \(m\) and assign each one to one of \(t\)
anchor offsets, giving at most
\[
    B^t\sum_{j\le m}\binom Rj t^j
          \le B^t(m+1)(etR/m)^m=N^{\zeta+o(1)}
\]
choices for large \(N\). The modulus again determines the centre.

Every isolated vertex of an induced set still under consideration
is marked. If the graph has \(M\) marked vertices and maximum
degree \(D\), the sum of \(z^{|U|}\) over all such sets is at most
\[
                  \exp\big(Mz+Nz((1+z)^D-1)\big).
\]
This is \cite[Lemma T11.4]{PoulyP1}. To see it, cover all
nonisolated vertices by an inclusion-minimal edge cover. Each edge
has a degree-one end in the cover, so the components are stars.
Allow arbitrary collections of marked singletons and stars with
at least one leaf. The product of one plus each possible weight
is bounded by the displayed exponential.
At \(z=2vpN^{\delta/2}\), both terms in the exponent are bounded,
since \(\zeta+\delta<1\). Removing the factor \(N^{\delta/2}\)
per window for \(|U|\ge s\) proves the second bound.
\end{proof}

\begin{cor}\label{cor:active}
Let \(W\) be a subspace of the span of the source values.
For every fixed integer \(h\ge1\) and \(v>0\),
\begin{equation}\label{eq:active}
 \sum_{\substack{|U|\ge h\\U\ {\rm active\ relative\ to}\ W}}
           v^{|U|}p_U \ll_{h,v,\eps} N^{-\min(h/2,2)+\eps}.
\end{equation}
The same bound holds if at least \(h\) new windows have a
nonzero projection in some relation relative to \(W\), with
all other new windows unrestricted.
\end{cor}
\begin{proof}
For large sizes take \(t=2\) in Lemma~\ref{lem:cert}. Every nonzero
class requires at least two positions. Choose \(A_0\) large,
then \(b\) close enough to one, then \(\sigma\) with
\(A_0(1-\sigma)<1\), so that the first exponent is below
\(-2+\eps/2\) and the degree condition holds. Take \(s\)
sufficiently large to make the second exponent less than \(-2\).
Use \eqref{eq:half} and \(p_x\le2p\) for the finitely many
smaller sizes. For the last assertion collect all participating
windows. They form an active set since no relation uses any of
the remaining windows. The free sum costs at most \(\exp(v\mu)\).
\end{proof}

\subsection{An extra half power for one marked group}

We record one consequence for fixed sizes. Let \(J\) consist of
\(j\) groups of bounded size, each compressible into one block
as in \eqref{eq:compression}, with at most \(B^{O(1)}\)
realizations at its centre. No assumption on their internal
directness is made. Suppose \(I=J\cup U\) is connected and
\(|U|=h\ge1\). Then, at fixed \(j,h\), the number of such
placements is
\begin{equation}\label{eq:mark}
                  O_\eps\big(N^{j-1+(h+1)/2+\eps}\big).
\end{equation}
Indeed some relation crosses from \(U\) to \(J\) with nonzero
sum on \(J\). Mark a group contributing a nonzero vector to
this sum. Fix the other \(j-1\) groups. All \(h\) windows and
the marked block are active relative to the span of the fixed
\(j-1\) groups. This follows
for each window by connectedness, collecting the terms from the
marked group into one vector even if that vector is zero for this
particular relation. Now use \eqref{eq:half} for \(h+1\)
new blocks. Compared with paying \(N^j\) for the group centres
and then using \eqref{eq:half}, the saving is \(N^{1/2}\).

\begin{lem}\label{lem:twoplus}
For any fixed \(h\ge1\),
\begin{equation}\label{eq:paircomp}
 \sum_{\substack{e\cap U=\varnothing,\ |e|=2,\ |U|=h\\
                         e\cup U\ {\rm connected}}}
       |c(e)|p_U \ll_{h,\eps} N^{-1-h/2+\eps}.
\end{equation}
In particular the sum of \(|c(I)|\) over incompatible connected
triples is \(O_\eps(\err)\).
\end{lem}
\begin{proof}
For \(e\notin\mathcal E_{H_0}\) use \eqref{eq:A}
with \(H_0\) sufficiently large and \eqref{eq:half} for \(U\)
relative to \(S_e\). For \(e\in\mathcal E_{H_0}\) compress
\(bV_x\cup aV_y\) and use \eqref{eq:mark} with \(j=1\).
The weight per choice is at most \(N^{-5/3-h+o(1)}\), giving
\(N^{-7/6-h/2+\eps}\). Finally, for an incompatible set,
\eqref{eq:fourier} gives
\begin{equation}\label{eq:incompat}
 |c(I)|\le p_I+\sum_{\substack{J\subsetneq I\\|J|\ge2}}
                          |c(J)|p_{I\setminus J}.
\end{equation}
In size three the first term costs \(O_\eps(\err)\) by
\eqref{eq:half}, and the other terms satisfy \eqref{eq:paircomp}.
\end{proof}

%% file: profiles.tex
\section{The twelve rational triples}\label{sec:profiles}

We now compute the third coefficient with absolute precision
\(O_\eps(\err)\). By Proposition~\ref{prop:fixed}, only triples
compressed into a single group need attention. With one centre
free, loss at most half a window gives at most \(N\) choices
up to logarithmic factors and probabilities of order at most
\(N^{-5/2+o(1)}\). This explains the strict cutoff in the table
of Section~\ref{sec:list}.

\subsection{Explicit finite sums}

For \(T=(u,v,w)\in\cT\), put \(m=\lcm(u,v,w)\) and
\((d_1,d_2,d_3)=(m/u,m/v,m/w)\). We use \(d_i\) here for step
sizes, with \(i=1,2,3\) indexing the three windows. Their normalized
predecessors are \(U_i=d_i(x_i-1)\). Define the box \(\cU_T(L)\)
of integer vectors \(U\) by
\[
   d_i\mid U_i,\qquad 0\le U_1<m,\qquad
   \max_i U_i-\min_i U_i\le 2d_1 B .
\]
The bound on \(U_1\) chooses one representative modulo a simultaneous
translation by \(m\). For \(U\) in the box use the progressions
\(A_i=U_i+d_i\{0,\dots,L\}\) and put \(n(U)=|\bigcup_i A_i|\).
For a triple of starts \(I=\{x_1<x_2<x_3\}\) represented by \(U\),
and \((s_1,s_2,s_3)\in\{-1,1\}^3\), prescribe the sign
\(s_i b_{x_i,j}\) at \(U_i+jd_i\). Let \(a_I(U)\) count the choices
agreeing at every shared point. For constant runs these prescriptions
are \(-s_i\) at \(U_i\) and \(s_i\) at each other point of \(A_i\).
In this case \(a_I(U)=a(U)\) is independent of the translation.
For constant runs define
\begin{equation}\label{eq:box}
       \beta_{\rm rat}
          =N\sum_{T=(u,v,w)\in\cT}
              \left(\frac2w-\frac1u\right)
                 \sum_{U\in\cU_T(L)} a(U)2^{-n(U)} .
\end{equation}
There are \(O(L^2)\) representatives per triple. The agreement and
the cardinality are finite tests on at most \(3B\) positions. The
integer zero and possible negative integers in a representative are
just coordinates. All arithmetic tests are on its positive translates.

Call the triples of starts whose normalized predecessors translate
into one of these boxes the \emph{retained triples}. Order the starts
increasingly. For large \(N\) no triple belongs to two boxes with
different slopes, by rational separation. For each representative
the number of translates giving starts in \(I_N\) is
\begin{equation}\label{eq:trans}
                   N(2/w-1/u)+O(L).
\end{equation}
Indeed a translation by \(mt\) gives starts \(u t+O(L)\),
\(vt+O(L)\), \(wt+O(L)\), in this order.

For general words put
\begin{equation}\label{eq:boxfield}
         M_{3,\rm rat}=\sum_{I\ {\rm retained}}
                       a_I(U)2^{-n(U)}\Delta_I .
\end{equation}
This deterministic sum is over all retained positions before omitting
any impossible starts. The representative \(U\) is the one for \(I\).
Write \(b_I^{(3)}=a_I(U)2^{-n(U)}\) there, and zero elsewhere.

\begin{prop}\label{prop:triple}
For the words of Section~\ref{sec:spaces},
\begin{equation}\label{eq:threecoeff}
  \sum_{|I|=3}|c(I)-b_I^{(3)}|\ll_\eps\err,\qquad
  A_3\ll_\eps N^{-41/30+\eps}.
\end{equation}
For constant runs \(\beta=\beta_{\rm rat}+O_\eps(\err)\).
Moreover, for all the words,
\begin{align}
 \sum_{\substack{|I|=3,\ I\ {\rm connected}\\ I\ {\rm not\ retained}}}
                      q(I)&\ll_\eps\err,\label{eq:outside}\\
          q(I)&\le N^{-71/30+o(1)}
                \quad\text{for each retained triple.}\label{eq:point}
\end{align}
\end{prop}
\begin{proof}
For \eqref{eq:outside} only connected compatible triples matter.
By Proposition~\ref{prop:fixed} we may assume that there is
one group, in which the slopes have bounded height.
At the endpoint ratio two there are \(B^{O(1)}\) placements
and \eqref{eq:coverE} gives rank at least \(2L-o(L)\).
Otherwise, unless the three slopes are in \(\cT\), the rank is
at least \(5L/2-o(L)\), including for repeated slopes. The number
of placements is \(NB^{O(1)}\). These cases give the required bound.

If the slopes are in \(\cT\), use the tree of matches defining
the group. Adjacent normalized predecessors differ by at most
\(d_1L\). The three predecessors have span at most \(2d_1L\), so
this is a retained triple. Conversely, in any retained box,
even without a tree of matches, the normalized union has width
\(O(B)\). Applying the private-coordinate estimate of
Section~\ref{sec:geom} and \eqref{eq:coverE} directly gives
\(\dim S_I\ge (3-19/30)L-o(L)\), proving \eqref{eq:point}.

To obtain an absolute error for the individual coefficients, use
Lemma~\ref{lem:twoplus} and the vanishing for disconnected
triples. Off the boxes, \eqref{eq:outside} bounds the compatible
part since \(c(I)\le q(I)\). On the boxes,
\eqref{eq:fourier} and the pair bounds give
\(|c(I)-q(I)|\le N^{-8/3+o(1)}\) per triple, since the slopes are
distinct and fixed. This estimate also applies if a marginal
vanishes, with both triple quantities zero. In applying the pair
bounds, the fixed reduced ratio on a box has displacement
\(O(B)\), possibly beyond \eqref{eq:align}. Its normalized pair
still has logarithmic width and at most \(L/3+O(1)\) literal
matches, so the same private-coordinate argument applies. Here we may sum over all
boxes before discarding impossible starts.

For a fixed \(U\), outside \(N^{1/2+o(1)}\) translations, every
distinct normalized integer has an odd prime valuation at a prime
larger than a fixed multiple of \(B\) exceeding the full diameter.
This follows from \cite[Lemma T1.3, (T1.1)]{PoulyP1}, applied to
each of the \(O(B)\) offsets. The prime is private to the integer.
The normalized signs are therefore independent fair signs. Since
normalization does not change \(J_x\), the exact joint probability
on these translates is \(a_I(U)2^{-n(U)}\).
Both this expression and the actual probability are at most
\(N^{-71/30+o(1)}\) on exceptional translates, by the merging bound.
Their total cost is \(N^{1/2-71/30+o(1)}\). This proves the first
bound of \eqref{eq:threecoeff}, and the second follows by counting
\(O(NB^2)\) retained positions with \eqref{eq:point}.
Finally direct expansion of \eqref{eq:cum}, as in
\cite[(2.7)]{PoulyP1}, gives
\begin{equation}\label{eq:k3}
 \beta=\sum_{|I|=3}c(I)-\sum_{e=\{x,y\}}(p_x+p_y)c(e)
               +\tfrac13\sum_x p_x^3
        =\sum_{|I|=3}c(I)+O(pA_2+p^2\mu).
\end{equation}
For constant runs apply \eqref{eq:trans} to each representative,
giving \eqref{eq:box} with the stated error.
\end{proof}

\subsection{The coefficient for each length residue}

For \(0\le r<30\), \(v\in5\Z\cap[0,60)\), \(w\in4\Z\cap[0,60)\)
define
\[
 e_r(v,w)=-2+\sum_{j=0}^r
   \big(\one_{6\mid v+5j}+\one_{6\mid w+4j}
             +\one_{5\mid w+4j}-\one_{30\mid w+4j}\big).
\]
Here \(v,w\) are residues of positions. Put
\begin{equation}\label{eq:residue}
 C_r=\frac{2^{-19r/30}}{10800}
       \sum_{\substack{v,w\ {\rm as\ above}\\
                       6\nmid v,\ 6\nmid w,\ 5\nmid w}}
                      2^{e_r(v,w)}.
\end{equation}
In particular the sum at \(r=0\) is \(10\cdot8/4=20\).

\begin{proof}[Proof of \eqref{eq:beta}]
For constant runs, all triples in \eqref{eq:box} except \(10:12:15\) cost together
\(O(L^2 Np^3 2^{11L/18})\), by the gap in the table. For the leading
triple write \(U,V,W\) for the normalized predecessors, \(a=V-U\),
\(b=W-V\). The three intervals have lengths \(6L,5L,4L\).
Denote their pairwise intersection lengths by \(l_{ij}\), their
triple intersection length by \(l_{123}\). The merging loss satisfies
\begin{align*}
 3B-n(U,V,W)
    &= l_{12}/30+l_{13}/12+l_{23}/20-l_{123}/60+O(1)\\
    &\le 19L/30-\big((5L-l_{12})+(4L-l_{23})\big)/30+O(1).
\end{align*}
For the inequality use \(l_{13}\le4L\) and
\(l_{13}+l_{23}-l_{123}\le4L\). The two deficits in parentheses are
the distances of \(a,b\) from \([0,L]\), capped at \(5L,4L\),
respectively. In the box \(|a|,|b|=O(L)\). Summing a geometric series
in each exterior distance, the pairs outside \(0<a,b<L\), including
the boundary, contribute \(O(Lp^3 2^{19L/30})\) before the translation
factor. In fact one coordinate then has a bounded weighted sum and
the other has sum \(O(L)\).

Within the strict inequalities every pair has shared interior
positions for large \(L\). The orientations must be equal. The only
possible conflicts are the second predecessor on the first lattice
and the third predecessor on either earlier lattice. They are avoided
exactly by the three exclusions in \eqref{eq:residue}, with
\(v=V\bmod60,\ w=W\bmod60\). There are then two orientations.
The count of repeated coordinates uses \(V+5j\) in the first
lattice and \(W+4j\) in either of the first two. Thus
\[
      a(U,V,W)2^{-n(U,V,W)}
              =p^3 2^{19\lfloor L/30\rfloor+e_r(v,w)} .
\]
The term \(-2\) in \(e_r\) comes from \(2/2^{3B}=p^3/4\). One
complete period of thirty indices contributes \(5+10+6-2=19\).

There are ten choices of \(U\) modulo 60. For each fixed residue
pair the numbers of choices of \(a\), then \(b\), are \(L/60+O(1)\)
each. The translation factor is \(N/30\) in \eqref{eq:box}.
Multiplying gives \(10/(30\cdot60^2)=1/10800\).
Finally \(Np^3 2^{19L/30}=Np^{71/30}
=\lambda^{71/30}N^{-41/30}\). All the stated errors are within
the relative \(O_C(1/L)\), by taking a sufficiently small fixed
\(\eps\) in Proposition~\ref{prop:triple}.
\end{proof}

%% file: tail.tex
\section{Connected terms through the stopping boundary}\label{sec:tail}

To separate a product of two pair terms from an actual four-window
dependence we need absolute estimates on the centred coefficients.
We first handle each fixed size and then remove the size restriction.

\begin{prop}\label{prop:tail}
For each fixed \(r\ge4\),
\begin{equation}\label{eq:cfixed}
   \sum_{\substack{|I|=r\\I\ {\rm connected}}}
                         |c(I)|\ll_{r,\eps}\exacterr .
\end{equation}
For every fixed \(u>0\),
\begin{equation}\label{eq:tail}
     \sum_{\substack{I\ {\rm connected},\ |I|\ge4\\
                      \rho(I)\le6L}}u^{|I|}|c(I)|\ll_{u,\eps}\exacterr .
\end{equation}
\end{prop}

\subsection{Incompatible connected families}

\begin{proof}[Proof of \eqref{eq:cfixed}]
Use induction on \(r\ge4\). For compatible sets
\(0\le c(I)\le q(I)\), so Proposition~\ref{prop:fixed}
suffices. For incompatible sets use \eqref{eq:incompat}.
The term \(p_I\) sums to \(O_\eps(N^{-r/2+\eps})\)
by \eqref{eq:half}, and the pair terms cost
\(O_\eps(N^{-2+\eps})\) by \eqref{eq:paircomp}.

For each remaining \(J\subsetneq I\) in \eqref{eq:incompat}
put \(h=r-|J|\ge1\). Given \(J\), the complement has
independent mass \(O_\eps(N^{-h/2+\eps})\) by
\eqref{eq:half}, since \(I\) is connected. If \(J\) contains
a connected component of size at least four, use the induction
hypothesis on that component. Sum the remaining components
freely, using \eqref{eq:A}, \eqref{eq:threecoeff} and induction.
Singleton components give zero.

For a triple \(J\) outside the boxes the absolute sum is
\(O_\eps(\err)\) by \eqref{eq:threecoeff}, so the complement
suffices. Within a box
\(|c(J)|\le N^{-71/30+o(1)}\) by \eqref{eq:point} and the
pointwise comparison with \(q(J)\) in its proof. We can
compress \(J\) into one block. By \eqref{eq:mark} the sum is
\[
        \ll_\eps N^{(h+1)/2-71/30-h+\eps}
                           \ll_\eps N^{-2+\eps}.
\]

If \(J\) consists of two dependent pairs in direct sum, and
at least one is outside \(\mathcal E_5\), \eqref{eq:A} gives
absolute mass \(O_\eps(N^{-5/6-2/3+\eps})\) before the
complement. If both are in \(\mathcal E_5\), use
\eqref{eq:mark} with \(j=2\) and
\(|c(J)|\le N^{-10/3+o(1)}\). This gives
\(O_\eps(N^{1+(h+1)/2-10/3-h+\eps})\).
Every other nonzero product of pair and triple components
has at least three pairs, a triple and a pair, or two triples.
Its total is \(O_\eps(N^{-2+\eps})\) already. Taking internal
margins small completes the induction.
\end{proof}

\subsection{Deleting small projections}

\begin{proof}[Proof of \eqref{eq:tail}]
Use \eqref{eq:cfixed} through size 1503. For each larger \(I\)
choose a compatible subset \(A\subseteq I\) of largest nullity,
allowing the empty set. In a set \(D\) the dimension of the
projection of \(K(D)\) onto \(S_x\) is
\(\rho(D)-\rho(D\setminus\{x\})\).
Starting at \(A\), delete windows for which this dimension is
at most ten until none remains. Call the resulting subset \(D\).
It may be empty. It is compatible, and
\begin{equation}\label{eq:peel}
       |c(I)|\le 2^{|I|}2^{10|I\setminus D|}p_{I\setminus D}q(D).
\end{equation}
Indeed, expanding the centred product, every nonzero term
\(q(J)p_{I\setminus J}\) is at most \(p_I2^{\rho(A)}\).
Each deletion costs at most ten dimensions. Summing the right
side over all possible subsets needs no factor for histories.

If \(|D|<1500\), at least four windows remain in \(I\setminus D\).
They form an active extension relative to \(S_D\) by connectedness.
Apply \eqref{eq:active} with \(h=4\), \(v=2^{11}u\).
At each fixed size the sum of \(q(D)\) is bounded. This follows
by factoring over connected components, using \(\mu=O(1)\),
the pair bounds, \eqref{eq:outside}--\eqref{eq:point} and
\eqref{eq:qfixed}. The empty set has weight one. Thus this
case costs \(O_\eps(N^{-2+\eps})\).

If \(|D|\ge1500\), every window in \(D\) has a relation using
at least twelve positions in it. Lift the projection space
linearly to the formal even selections and take eleven independent
coordinate functionals. Set all eleven to one. The resulting even
selection has at least twelve ones and comes from a relation.
Now \(q(D)\le p_D2^{6L}\), since \(\rho(D)\le\rho(I)\).
Use Lemma~\ref{lem:cert} without sources, with
\[
     t=12,\quad A_0=16,\quad b=4/5,\quad \sigma=47/50,
     \quad s=1500,\quad v=2u .
\]
Then \(\delta=3/250\), \(A_0(1-\sigma)=24/25\)
and \(t/A_0+\delta<1\). Including the rank factor \(2^{6L}\),
the two exponents in \eqref{eq:cert} become
\[
                6-tb+2t/A_0=-21/10,\qquad
                6-s\delta/2=-3.
\]
The complements in \eqref{eq:peel} sum freely at cost at most
\(\exp(2^{11}u\mu)\). This proves the proposition.
\end{proof}

The deletion of small projections follows
\cite[Proposition T12.11]{PoulyP1}. The conditional estimate
\eqref{eq:active} allows the residue to be empty. In particular
\eqref{eq:tail} needs no additional cutoff on \(|I|\).

%% file: law.tex
\section{Recovering the distribution}\label{sec:law}

The stopping rule retains every triple and every union of two
pairs in direct sum. It also leaves three further windows of
rank. Thus any independent complement lost in the expansion
has at least four participating sites, for which
\eqref{eq:active} gives the full power two.

\subsection{Which products to retain}

Write \(\cD=\{I:\rho(I)\le5L\}\). This class is hereditary because
restriction to a subset cannot increase nullity. Put
\[
        T_{\cD}=\sum_{I\in\cD}q(I)\Delta_I,\qquad
          \mathbf J=(J_x)_{x\in I_N}.
\]
Order the starts once and for all. Let \(\partial\cD\) consist of
the sets outside \(\cD\) that enter it on removal of their last
element. The stopping identity in \cite[\S4]{PoulyP1}, an instance
of the product identity in \cite[p.~1, \textup{(*)}]{Zei}, gives
\begin{equation}\label{eq:stop}
       \|\Law(\mathbf J)-T_{\cD}\|_1
             \le\sum_{I\in\partial\cD}2^{|I|}q(I).
\end{equation}
Indeed expand the finite product of \(\delta_{\mathbf0}+J_x\Delta_x\).
Group excluded terms at their first excluded prefix \(I\).
All later factors sum to a random probability measure. The expected
norm of its product with \((\prod_{x\in I}J_x)\Delta_I\) is
bounded by \(2^{|I|}q(I)\).

A boundary set has \(\rho(I)\le6L\) since adding a window adds
at most \(L\) dimensions of nullity. For both \(\cD\) and its
boundary, expand \(q(I)\) by the second identity in
\eqref{eq:fourier}. In the sum over \(J\subseteq I\) retain
\begin{itemize}
\item the empty set, pairs and triples,
\item sets with two connected parts, each a pair.
\end{itemize}
Denote the class of retained subsets by \(\cS\). In the second
case, the pairs are dependent and their spans are in direct sum.
For the discarded terms, sum the independent complements freely,
at cost \(\exp(2\mu)\). Every connected part has \(\rho\le6L\).
The weight sums of pairs, triples and larger parts, including the
factors \(2^{|J|}\), are bounded by \(4A_2,8A_3\) and the sum in
\eqref{eq:tail}. Ignoring disjointness and directness gives the
exponential series in these three weights, since components are
unordered. A discarded nonzero product contains a part of size at
least four, three pairs, a triple and a pair, or two triples.
Hence the discarded terms cost at most a constant times
\[
                N^{-\gamma+\eps}+A_2^3+A_2A_3+A_3^2
                            \ll_\eps\exacterr .
\]

For each Bernoulli law
\(\xi_x=\delta_{\mathbf0}+p_x\Delta_x\) write
\(B_J=\mathop{*}_{x\notin J}\xi_x\). We obtain
\begin{equation}\label{eq:bern}
       \left\|\Law(\mathbf J)-
            \sum_{J\in\cS} c(J)\Delta_J*B_J\right\|_1
                                      \ll_\eps\exacterr.
\end{equation}
To verify this, complete the independent complements of retained
terms in \(T_{\cD}\) to all sets. The extra terms and the retained
terms on the boundary are each bounded in norm by
\[
   \sum_{I\notin\cD}2^{|I|}
                   \sum_{\substack{J\in\cS\\J\subseteq I}}
                             |c(J)|p_{I\setminus J}.
\]
For \(J\in\cS\), \(\rho(J)\le2L\). The dimension gained in
passing to \(I\) is the nullity of the new spaces relative to
\(S_J\), and exceeds \(3L\). Only participating sites contribute
to it, each at most \(L\). There are therefore at least four
participating sites. By \eqref{eq:active}, the sum of their
complements including all inactive sites is \(O_\eps(N^{-2+\eps})\)
uniformly in \(J\). Finally
\(\sum_{J\in\cS}2^{|J|}|c(J)|\ll 1+A_2+A_3+A_2^2\ll1\).
This proves \eqref{eq:bern} by \eqref{eq:stop}.

\subsection{The coefficient of the two pairs}

Set \(C_2^\circ=\sum_e c(e)\Delta_e\). Then
\begin{equation}\label{eq:two}
   \left\|\sum_{\substack{J\in\cS\\|J|=4}}c(J)\Delta_J
        -\frac12 C_2^\circ*C_2^\circ\right\|_1\ll_\eps N^{-2+\eps}.
\end{equation}
In the half-square remove repetitions, pairs sharing one start
and disjoint pairs whose spans intersect. The first two exclusions
cost \(O_\eps(A_2N^{-3/2+\eps})\) by \eqref{eq:exceptions}.
Take \(H_0\) sufficiently large depending on the required margin.
For the third exclusion, two pairs outside \(\mathcal E_{H_0}\)
cost \(O_\eps(N^{-2+\eps})\) by \eqref{eq:A}. For two pairs in
\(\mathcal E_{H_0}\), compress both and use \eqref{eq:half}.
Their effective spaces meet by \eqref{eq:compression}, so there
are \(O_\eps(N^{1+\eps})\) possibilities of weight
\(N^{-10/3+o(1)}\) or less. In the mixed case fix the outside
pair. By \eqref{eq:half}, at most \(O_\eps(N^{1/2+\eps})\)
compressed blocks meet its span, each with weight at most
\(N^{-5/3+o(1)}\). Multiplying by the outside sum in
\eqref{eq:A} suffices. Conversely, the direct pair partition of
any retained four-element set is unique, giving the factor
\(1/2\). All products of four differences have norm at most sixteen.

\subsection{Why the diagonals matter}

\begin{proof}[Proof of Theorem~\ref{th:field}]
Write \(H=\tfrac12\sum_x p_x^2\Delta_x^{*2}\), so
\(M_2=C_2^\circ-H\) and \(\|H\|_1=O(N^{-1})\).
The logarithm of each \(\xi_x\) is given by its convergent power
series since \(2p_x=o(1)\). Summing those logarithms gives
\(M_1-H+O_{\ell^1}(\sum_x p_x^3)\). Thus
\begin{align*}
 B_\varnothing&=\Exp(M_1)*(\delta_{\mathbf0}-H)
                             +O_{\ell^1}(N^{-2}),\\
 B_e&=\Exp(M_1)*\left(\delta_{\mathbf0}-H
                            -\sum_{x\in e}p_x\Delta_x\right)
                             +O_{\ell^1}(N^{-2}),\\
 B_J&=\Exp(M_1)+O_{\ell^1}(N^{-1})\qquad(3\le|J|\le4).
\end{align*}
In the last line the error enters with
\(O((A_3+A_2^2)/N)\) in \eqref{eq:bern}. In the pair line the
linear correction is needed at the sharper precision, since
\(A_2/N\) can be larger than \(N^{-2+\eps}\).

Combine these identities with \eqref{eq:two}. The product
\(-H*C_2^\circ\) is the cross term in \(\tfrac12 M_2*M_2\).
The removed sites in the pair line give the repeated-site terms
with two distinct indices in \(M_3\). The single-site cubic
sum has norm \(O(N^{-2})\) and can be included at this cost.
The resulting expression for the field is
\[
    \Exp(M_1)*
       \left(\delta_{\mathbf0}+M_2+M_3+\tfrac12 M_2*M_2\right)
                    +O_{\ell^1}(N^{-\gamma+\eps}).
\]
By \eqref{eq:A} and \eqref{eq:threecoeff}, the omitted terms of
the exponential, including the mixed product of \(M_2\) and
\(M_3\), cost \(O_\eps(N^{-2+\eps})\). This proves
\eqref{eq:field}. Also
\(\|M_3-M_{3,\rm rat}\|_1\ll_\eps\err\)
by \eqref{eq:threecoeff} and the bound on \(A_2/N\).
The replacement follows since all three exponents have bounded norm.

Sending the vector to the sum of its coordinates commutes with
convolution, taking \(\Delta_x\) to \(\Delta\).
The first two terms in the exponent become
\(\mu\Delta\) and \((\alpha/2)\delt2\), since
\(\alpha=2\sum_e c(e)-\sum_x p_x^2\).
By \eqref{eq:k3} the third becomes exactly \(\beta\delt3\).
This proves \eqref{eq:scalar}. Expanding the last two exponent
terms gives \eqref{eq:expansion}.
\end{proof}

Theorem~\ref{th:main} follows by taking the word for constant runs
and using Section~\ref{sec:profiles} for the coefficient and its
equivalent.

\begin{cor}\label{cor:higher}
For the words of Section~\ref{sec:spaces}, at every fixed order
\(j\ge4\) the factorial cumulant of \(Z\) is \(O_{j,\eps}(\exacterr)\).
\end{cor}
\begin{proof}
All fixed moments of \(Z\) are bounded, by the fixed-size estimates
on the sums of \(q\) used in the proof of
Proposition~\ref{prop:tail}. The absolute variation of the scalar
reference in \eqref{eq:scalar} has bounded exponential moments
of any fixed order, by majorizing its convolution series with the
absolute coefficients. For a measure difference \(\nu\), H\"older
bounds \(\sum k^j|\nu\{k\}|\) by
\(\|\nu\|_1^{1-1/a}(\sum k^{ja}|\nu\{k\}|)^{1/a}\)
for any integer \(a>1\). Take \(a\) large in terms of the margin.
Each factorial cumulant is a polynomial in the moments up to its
order. Those of the reference vanish beyond degree three by its
logarithmic generating function.
\end{proof}

%% file: fourth.tex
\section{A fourth interaction visible at the sites}\label{sec:fourth}

We return to constant runs. The four slopes of Lemma~\ref{lem:four}
supply an event whose probability has order \(L^3N^{-2}\).
We will show that the cubic signed reference assigns asymptotically
negligible variation to this event. To pass from expected occurrences
to a probability we first determine what happens to the rest of the
field when a fixed configuration is present.

\subsection{Conditioning on a translated configuration}

Take fixed integer slopes \(0<a_1\le\cdots\le a_k<2a_1\)
and integer offsets \(r_i=O(B)\), which can vary with \(N\).
Let \(F_t\) consist of the starts
\[
             x_i=a_it+r_i,\qquad 1\le i\le k ,
\]
where \(t\) ranges over the set \(\mathcal A\) of integers for
which all starts lie in \(I_N\). Require \(|r_i-r_j|\ge L\)
for distinct indices of equal slope. There are
\((2/a_k-1/a_1)N+O(B)\) translations. Normalize by
\(m/a_i\), with \(m=\lcm_i a_i\). Removing \(mt\) gives the
fixed progressions
\[
       (m/a_i)\big(r_i-1+\{0,\ldots,L\}\big).
\]
Write \(n\) for the size of their union, \(a\) for the number
of agreeing orientations of the words, as in
Section~\ref{sec:profiles}. Assume \(a>0\), and put \(q_*=a2^{-n}\).

Write \(P\) for the product of the Bernoulli laws of parameters
\(p_x\) at all sites. Set \(E_t=\{J_x=1\ (x\in F_t)\}\)
and write \(\mathbf J^{(t)}\) for the field with these sites set
to zero. Denote by \(\nu_t\) the measure
\(\nu_t(A)=\PP(E_t,\ \mathbf J^{(t)}\in A)\).

\begin{thm}\label{th:palm}
There is a constant \(c>0\), uniform in the offsets for fixed
slopes and fixed offset bound, such that
\begin{equation}\label{eq:palm}
     \sum_{t\in\mathcal A}\|\nu_t-q_* P\|_1
                 \ll N^{-c}|\mathcal A|q_* .
\end{equation}
The same holds for any one word used at all sites with its sign
reversal, subject to \eqref{eq:exclusion}, computing \(a\)
with this word.
\end{thm}

When \(q(F_t)>0\), the probability law \(\nu_t/q(F_t)\) is
a reduced Palm distribution on the finite grid. For the underlying
notion see \cite[\S2, (2.1)]{CX} and \cite[\S\S3.2--3.3, 5.1]{CMW}.
The estimate is averaged over translations, with their occurrence
weights. Compare the positive conditional sums for a pair in
\cite[Proposition T10.5]{PoulyP1}. The conditioning here also
differs from revealing small primes or averaging a void deficit
over target configurations as in \cite[\S6 and companion,
Corollary G.5]{PoulyRuns}.

\begin{proof}
The argument on private primes in Section~\ref{sec:profiles}
gives \(q(F_t)=q_*\) outside \(N^{1/2+o(1)}\) translations.
For all \(t\), the rank of the normalized group gives
\(q(F_t)\le q_*N^{o(1)}\). Thus the error from replacing the
masses alone costs \(O(N^{1/2+o(1)}q_*)\).

For \(q(F_t)>0\) put \(W=S_{F_t}\), and compare the conditional
field off \(F_t\) with the independent Bernoulli variables there.
Setting the \(k\) sites to zero in \(P\) costs \(O(p)\).
Use the stopping argument \eqref{eq:stop} for both laws, with
retained sets those for which the new spaces together with \(W\)
are in direct sum. The two retained expressions are equal.
Order the sites with \(S_z\cap W\ne0\) first. Any first excluded
prefix involving such a site consists of that site alone.
For all other prefixes \(I\) at first exclusion the relative nullity
\[
        d(I)=\dim W+\sum_{z\in I}d_z-\dim(W+S_I)
\]
is at most \(L\). The conditional probability is bounded by
\(p_I2^{d(I)}\), as is the independent one.

Collect the participating sites \(D\) in such a prefix, as in
Corollary~\ref{cor:active}. The nullity equals \(d(D)\). The inactive spaces are in direct
sum with one another and with \(W+S_D\), since a relation using
any of them would make it active. Their probabilities therefore
factor out even when the active events are incompatible.
The inactive complement sums freely at cost \(\exp(2\mu)\).
If at least three sites participate, use \eqref{eq:active}
with \(h=3\) and \(2^{d(D)}\le2^L\), giving
\(O_\eps(N^{-1/2+\eps})\). One participating site is impossible
here by the ordering.

Suppose two sites \(y,z\) participate. Their spaces are each
disjoint from \(W\). If \(S_{\{y,z\}}\cap W=0\), they form
a dependent pair and the conditional probability on that pair
is its ordinary probability. Summing the latter and the independent
weight costs \(O(A_2)\). In using the actual conditional probability
here, the inactive sites factor independently for both laws.
Otherwise \(S_{\{y,z\}}\) meets \(W\). For \(d(D)<L/10\)
use \eqref{eq:half} for the two new sites and the bound
\(p_y p_z2^{L/10}\), giving \(O_\eps(N^{-9/10+\eps})\).

For \(d(D)\ge L/10\), the kernel modulo \(W\) projects
injectively onto each of the two new spaces by individual
disjointness. If a ratio between their windows occurs in at least
\(L/100\) pairs of positions, compress them into one block.
Its span meets \(W\), so \eqref{eq:half} leaves
\(O_\eps(N^{1/2+\eps})\) choices. Otherwise lift the kernel
linearly to the two new windows and the fixed normalized block
of \(F_t\). Remove the positions of any repeated ratio between
the two new windows, at cost at most \(2L/100\) dimensions.
For either new window, two matches at a common ratio with the
fixed block determine its centre given the offsets. In the absence
of such matches apply Lemma~\ref{lem:anchor} to that window.
Thus in this case there are \(O_\eps(N^\eps)\) pairs.
Since \(p_y p_z2^L\ll N^{-1}\), this finishes the two-site case.

It remains to bound first exclusions consisting of a single \(z\).
Put \(d=\dim(S_z\cap W)>0\). The independent weight on such sites
and both weights for \(d<L/10\) cost \(O_\eps(N^{-2/5+\eps})\)
by \eqref{eq:half}. For the remaining conditional probabilities
we will sum \(q(F_t\cup\{z\})\) over \(t,z\).

If no ratio between the new window and the normalized block of
\(F_t\) occurs at least \(L/100\) times, the same removal of
repeated matches leaves large projections on both blocks.
Lemma~\ref{lem:anchor} counts \(O_\eps(N^\eps)\) pairs of
centres in all. Each joint probability is at most \(q_*N^{o(1)}\).

Otherwise the two blocks compress further by bounded multipliers.
There are \(NB^{O(1)}\) placements. At extreme ratio two there
are only \(B^{O(1)}\), for which the preceding pointwise bound
suffices. In the strict dyadic range write \(u\) for the new
slope in the primitive list of all \(k+1\) slopes. A different
slope cannot be divisible by \(u\), since their ratio is strictly
between \(1/2\) and two. Thus the rational points of exact
denominator \(u\) in the new interval are absent from all
different old grids. At an equal slope, compatibility ensures
disjoint interiors. There are at least
\(L\varphi(u)/u-O(1)\) new points. The rank estimate for the
normalized group now gives
\[
        q(F_t\cup\{z\})\le q_*N^{-\varphi(u)/u+o(1)} .
\]
Only a fixed finite set of slopes occurs, so this is a fixed
power saving. The singletons therefore have the required cost
after summing over translations. Combining the estimates with
the initial mass comparison proves \eqref{eq:palm}.
\end{proof}

\subsection{An event on four sites}

Use \(x_1<x_2<x_3<x_4\), \(x_i\in I_N\), and set
\(U_i=d_i(x_i-1)\) with steps \((15,12,10,8)\).
Let \(\cQ\) consist of all such sets \(F\) satisfying
\[
  (U_1,U_2,U_3,U_4)\equiv(0,12,10,8)\pmod {120},
  \qquad 0<U_{i+1}-U_i<L\quad(1\le i<4).
\]
Call \(\mathcal B\) the event that at least one of these sets
has a positive count at each of its four sites. Write
\(\Xi=\Exp(M_1+M_2+M_3)\) and \(|\Xi|\) for its variation measure.

\begin{thm}\label{th:fourth}
For constant runs put
\(m_B=2\lfloor B/5\rfloor+2\lfloor B/3\rfloor-\lfloor B/15\rfloor\).
Then
\begin{align}
 \PP(\mathbf J\in\mathcal B)&=
       \frac{NL^3}{120^4}\,2^{1-4B+m_B}\big(1+O(1/L)\big),
                                                    \label{eq:fourprob}\\
 |\Xi|(\mathcal B)&\le N^{-7/3+o(1)} .               \label{eq:foursigned}
\end{align}
Consequently \(\|\Law(\mathbf J)-\Xi\|_1\gg L^3N^{-2}\).
Under Hypothesis~\ref{hyp:rad} the power two in \eqref{eq:field}
is optimal up to arbitrary fixed power margins.
\end{thm}
The lower bound itself is unconditional. It tests the locations
of starts and does not give a lower bound in \eqref{eq:scalar}.

\begin{proof}
The normalized intervals of lengths \(15L,12L,10L,8L\) are
nested. Each pair of grids shares interior positions for large
\(L\), so all orientations must agree. The congruences ensure that
no later predecessor belongs to an earlier grid, giving exactly two
orientations. In the second grid the position of index \(j\),
\(0\le j\le L\), belongs to the first exactly for
\(5\mid j+1\). In the third grid the test for the union of the
earlier two is \(3\mid j+1\). In the fourth it is
\(3\mid j+1\) or \(5\mid j+1\). The number of positions lost is
therefore \(m_B\), and every such configuration has
\(q_*=2^{1-4B+m_B}\) in Theorem~\ref{th:palm}.

For each choice of the three differences of predecessors, translation
by \(120t\) gives the slopes \(8,10,12,15\). Each difference has
\(L/120+O(1)\) choices independently, and there are
\(N/120+O(L)\) translations. Theorem~\ref{th:palm} gives the
expected number of occurrences as
\(|\cQ|q_*(1+O(N^{-c}))\) with one \(c>0\) for all differences.
To estimate multiple occurrences, fix a candidate \(F\) and
restore ones at its four sites in an independent field of law
\(P\). The probability of another candidate entirely outside \(F\)
is at most \(|\cQ|(2p)^4\). Each fixed site belongs to \(O(L^3)\)
candidates by the three differences. A different candidate
sharing at least one of the four sites requires at least one
further start, so costs \(O(L^3p)\) in total. Apply
\eqref{eq:palm} to this event for each candidate and sum.
The expected number of occurrences on outcomes with at least two
is \(O(N^{-c'}|\cQ|q_*)\) for some \(c'>0\).
This proves \eqref{eq:fourprob}.

For \eqref{eq:foursigned}, form a positive measure \(\Lambda\)
by taking the exponential with the absolute values of all
coefficients displayed in \(M_j\), \(1\le j\le3\), and replacing
every \(\Delta_x\) by \(\delta_{\mathbf e_x}+\delta_{\mathbf0}\).
Then \(|\Xi|\le\Lambda\), and \(\Lambda\) has bounded total mass
by \eqref{eq:A} and \eqref{eq:threecoeff}.
Let \(G\) be the logarithm of its probability generating series,
without normalizing the mass. It is a polynomial of degree three.
For a nonempty \(D\subseteq F\), \(F\in\cQ\), write \(G_D\)
for its mixed derivative in these distinct coordinates at the
all-ones vector. We have
\[
  G_D\le
  \begin{cases}
     N^{-1+o(1)}& |D|=1,\\
     N^{-5/3+o(1)}& |D|=2,\\
     N^{-71/30+o(1)}& |D|=3,\\
     0& |D|=4 .
  \end{cases}
\]
Indeed, up to absolute factors the derivative is bounded by the
sum of absolute coefficients on terms containing \(D\). Expand
each \(|c(I)|\) by
\(\sum_{J\subseteq I}q(J)p_{I\setminus J}\) as a majorant,
and sum over at most two sites outside \(D\).
By \eqref{eq:propagation} for the joint factors and
\(\sum p_x=O(1)\) for the other factors, the result is at most
\(N^{o(1)}\sum_{A\subseteq D}q(A)p_{D\setminus A}\).
Repeated sites in the exponent only introduce extra bounded
factors. Within \(F\), all pair ratios are strictly interior,
and any triple loses at most \(19L/30+O(1)\) positions.
Thus the rank estimates of Sections~\ref{sec:geom}
and~\ref{sec:links} give the displayed bounds.

Differentiate \(\exp(G)\) once at each of the four sites.
The result is the mass of \(\Lambda\) times
\(\sum_{\pi}\prod_{D\in\pi}G_D\) over partitions of \(F\).
This bounds the measure of having positive counts at all four
sites. Two pairs give \(N^{-10/3+o(1)}\), a triple and a
singleton give \(N^{-101/30+o(1)}\), and the other partitions
are smaller. Summing over \(O(NL^3)\) choices proves
\eqref{eq:foursigned}. Since \(m_B=B+O(1)\), the lower bound
follows.
\end{proof}

%% file: alternating.tex
\section{Alternating runs and the first odd channels}\label{sec:alternate}

An alternating run of length at least \(L\) starts when the
predecessor equals the first sign and all subsequent signs in the
run alternate. Let \(Z,\mu,\alpha,\beta\) now refer to this count.
The pair \(2:3\) which drives \eqref{eq:alpha} has a different
effect here. At consecutive matches the indices in the two runs
advance by two and three. Only one sign reverses, so the two matches
cannot both be interior to the runs.

\begin{thm}\label{th:alternate}
For alternating runs, with \(s=L\bmod5\),
\begin{align}
  \mu&=\lambda+O_\eps(N^{-1+\eps}),\qquad
  \alpha\sim\frac{2(4+s)}{75\cdot 2^{s/5}}
                 \lambda^{9/5} L N^{-4/5},\label{eq:alphaa}\\
  |\beta|&+\|\Law(Z)-\cH_{\mu,\alpha}\|_1
             +\|\Law(Z)-Q_{\mu,\alpha}\|_1\ll_\eps\err .
                                                    \label{eq:no3}
\end{align}
Thus the Poisson distance at either the exact or nominal mean is
asymptotic to \(\alpha\|D_2(\mu)\|_1/4\).
\end{thm}

We give the finite terms as well. Following
\cite[(3.1)--(3.2)]{PoulyP1}, let \(a:b\) be a reduced interior
channel, \(a<b<2a\), and set
\begin{equation}\label{eq:Sab}
  S_{a,b}(L)=\sum_{j=1}^{\lfloor L/b\rfloor}
       h_j(L-1-aj)(L-1-bj),\qquad
       h_1=1,\quad h_j=2^{j-2}\quad(j\ge2).
\end{equation}
For an odd \(b\ge5\) put
\[
  R_b=2Np^2\!
       \sum_{\substack{b/2<a<b,\ \gcd(a,b)=1\\a\ {\rm odd}}}
                  (2/b-1/a)S_{a,b}(L).
\]
We claim for each fixed odd \(H\ge3\),
\begin{equation}\label{eq:odd}
        \alpha=\sum_{\substack{5\le b\le H\\b\ {\rm odd}}}R_b
                    +O_{H,\eps}(N^{-1+1/(H+2)+\eps}).
\end{equation}

\begin{proof}
The mean estimate follows from \cite[Proposition T2.1, (T2.3)]{PoulyP1},
which allows arbitrary affine prescriptions on the windows.
For the pair sum, use \eqref{eq:A} with \(H_0=H+1\), and absorb the
diagonal \(\sum p_x^2=O(N^{-1})\). In a fixed interior channel,
if \(a,b\) have different parity, two consecutive matches interior
to both runs would contradict alternation. All matches form a
consecutive interval in the common integer parameter. At most two
of them involve a predecessor. Thus compatible pairs have \(O(1)\)
matches. Their intersection has dimension \(o(L)\) by
\eqref{eq:pairrank}. Incompatible pairs cost at
most \(4p^2\). The whole fixed channel then costs \(O_\eps(N^{-1+\eps})\).

If \(a,b\) are odd, normalize to \(b V_x,a V_y\). Away from
\(N^{1/2+o(1)}\) pairs in the channel all distinct normalized
values have private primes as in the proof of
Proposition~\ref{prop:triple}. To see the count, fix
\(bx-ay\) in its \(O(B)\) range and then the normalized offset
of a deficient value. Lemma T1.3 of \cite{PoulyP1} gives the stated
bound, since the value fixes the pair. Both the actual and the
independent normalized probabilities on the exceptional set are
bounded by \(N^{-2+1/b+o(1)}\) for the joint event, and the marginal
products by \(4p^2\). Their total effect is \(O_\eps(N^{-1+\eps})\).

On independent normalized signs, multiplying the sign at each
integer \(k\) by \((-1)^k\) preserves the distribution. Since both
steps are odd, this changes both alternating events into constant
run starts. The predecessor changes with the required sign. Thus
the calculation of the complete pair coefficient is the one in
\eqref{eq:Sab}. Here are the details. In the expansion of a constant
start, a nonempty even selection has coefficient \(p\) times minus
one if the predecessor is selected, and \(p\) otherwise. To survive
in the covariance, the two selected sets must coincide after
normalization. In the original windows the common positions are
pairs \((at,bt)\). If the extreme parameters selected differ by
\(j\ge1\), there are \(h_j\) even selections including both extremes.
The first selected position has \(L+1-aj\) placements on the first
side, one at the predecessor. Their signed sum is \(L-1-aj\), including
the value \(-1\) if \(aj=L\). The other side gives \(L-1-bj\).
For each choice there are \(N(2/b-1/a)+O(L)\) translations, and
two orders for the pair. The translation errors sum to
\(O_b(p^2 L^3 2^{L/b})\). This proves \eqref{eq:odd}.

For \(s_b=L\bmod b\), the elementary geometric sums in
\cite[(3.2)]{PoulyP1} give
\begin{equation}\label{eq:pairlead}
     S_{a,b}(L)=2^{\lfloor L/b\rfloor-1}
            \left((b-a)(b+s_b-1)\frac Lb+O_b(1)\right).
\end{equation}
The first term comes from \(a:b=3:5\), with \(2/b-1/a=1/15\).
This gives \eqref{eq:alphaa}.

Finally, in a retained triple any pair with different 2-adic
valuations of the slopes has reduced steps of different parity.
For consistent orientations it has only \(O(1)\) matches by the
same argument as above. None of the twelve primitive triples has
all three slopes odd. Hence at most one pair can have more than a
bounded number of matches. Its loss is at most \(L/3+O(1)\).
Consequently \(\sum_I b_I^{(3)}\ll L^2 Np^3 2^{L/3}\).
Use \eqref{eq:threecoeff}, \eqref{eq:k3} and
Theorem~\ref{th:field}, noting that
\(\alpha^2\ll_\eps N^{-8/5+\eps}\). This proves \eqref{eq:no3}.
Since \(\mu\) stays bounded away from zero and \(\alpha>0\) tends
to zero, the two references are eventually probabilities.
\end{proof}

There is an immediate analogue of the finite-height hierarchy in
\cite[Theorem 8.1]{PoulyP1}. For each fixed odd \(H\ge3\), put
\(\widehat\alpha_H=\sum_{5\le b\le H,\ b\ {\rm odd}} R_b\).
Using \(\lambda,\widehat\alpha_H\) in either the quadratic or
Hermite reference gives total variation error asymptotic to
\[
                     \tfrac14 R_{H+2}\|D_2(\lambda)\|_1 .
\]
Indeed \(a=b-2\) is admissible at every odd \(b\ge5\), so
\eqref{eq:pairlead} gives \(R_b\asymp_b L N^{-1+1/b}\) in the band.
Apply \eqref{eq:odd} through height \(H+2\) and use the mean
estimate and \eqref{eq:no3}. The powers are indexed by odd heights
because of the agreement required at consecutive matches.

%% file: fitting.tex
\section{Choosing the parameters}\label{sec:fit}

The exact mean need not minimize total variation. In this section we
return to constant runs. We optimize over all Poisson laws, all Hermite
laws with nonnegative jump rates, and all quadratic references
\(Q_{m,2a}=\Pi_m+aD_2(m)\) that are probability measures, with \(m\ge0\).
Write the respective infima of the distances from \(\Law(Z)\) as
\(d_P,d_H,d_Q\). Put
\[
           A=\alpha/2,\qquad T=A^2/2,\qquad D_j=D_j(\mu).
\]
The following finite-dimensional minima keep the precision of the
signed expansion. Their variables are displacements of the mean and
the coefficient of the second difference.

\begin{thm}\label{th:fit}
Uniformly in the critical band,
\begin{align}
 2d_P&=\min_{x\in\R}
  \|AD_2+TD_4+\beta D_3-xD_1-(x^2/2)D_2\|_1
                 +O_\eps(\err),\label{eq:optp}\\
 2d_H&=\beta\min_{x,y\in\R}\|D_3-xD_1-yD_2\|_1
                 +O_\eps(\err),\label{eq:opth}\\
 2d_Q&=\min_{x,y\in\R}\|TD_4+\beta D_3-xD_1-yD_2\|_1
                 +O_\eps(\err).\label{eq:optq}
\end{align}
In particular the three distances have orders \(A,\beta,T\),
respectively. For Poisson approximation the leading formula is
\begin{equation}\label{eq:median}
             2d_P=A\min_{t\in\R}\|D_2-tD_1\|_1+O(A^2).
\end{equation}
One can take any weighted median of
\(D_2\{k\}/D_1\{k\}\) with weights \(|D_1\{k\}|\), omitting zero
denominators, for \(t\) in \eqref{eq:median}.
\end{thm}

\begin{proof}
A Poisson law competing with \(\po\) has mean \(m=\mu+O(A)\), by
the atom at zero and Theorem~\ref{th:main}. For a Hermite law with
exponent \(m\Delta+a\delt2\), the logarithm of its mass at zero
is \(-m+a\), and the ratio of its masses at one and zero is
\(m-2a\). Hence any law competing with \(\cH_{\mu,\alpha}\)
has \(|m-\mu|+|a-A|=O(\beta)\), by \eqref{eq:htv}. These statements
also hold within an additional fixed multiple of the indicated
error, so existence of a globally optimal law is not needed.

For a quadratic probability \(Q_{m,2a}\), \(a\ge0\). A negative
coefficient gives negative masses in the tail for \(m>0\), and
at two for \(m=0\). The atom at zero and the same ratio are now
\(e^{-m}(1+a)\) and \(m-2a/(1+a)\).
A competitive law is within \(O(T)\) of \(Q_{\mu,\alpha}\), so
these two formulas bound \(m\), then \(a\). On any convergent
subsequence with \(\mu\to t\), the limits must give the law
\(\Pi_t\). The generating function identity
\[
 e^{m(z-1)}(1+a(z-1)^2)=e^{t(z-1)}
\]
for the limiting parameters forces \(m=t,\ a=0\) by its first
two derivatives at one. Thus \(|m-\mu|+a=o(1)\) uniformly.
The log atom and ratio have a nonsingular Jacobian at \((t,0)\),
with rows \((-1,1),(1,-2)\). By local inversion,
\(|m-\mu|+|a-A|=O(T)\).

The measures \(D_1,\dots,D_4\) are linearly independent. Their
generating functions have a common exponential factor and distinct
powers of \(z-1\). On any compact interval of positive means the
norm of a linear combination is thus bounded below by a uniform
positive constant times the sum of the absolute coefficients, by
compactness. In particular all minima in the theorem exist and
their displacements satisfy the bounds just obtained, with the
variables in \eqref{eq:opth} scaled by \(\beta\).
Conversely all bounded multiples of these displacements are feasible
for large \(N\). For Hermite use \(\beta=o(A)\) and \(\mu\asymp1\).
For the quadratic law the ratio
\(D_2(m)\{k\}/\Pi_m\{k\}=1-2k/m+k(k-1)/m^2\)
is bounded below uniformly in \(k\) and in the indicated means.

Taylor expansion in \(\ell^1\) now proves \eqref{eq:optp}--\eqref{eq:optq}.
In the first case retain the quadratic term in \(m-\mu\), with
error \(O(A^3)\). In the second the linearization at the exact
Hermite parameters differs from the one at \((\mu,0)\) by
\(O(A\beta)\) on these displacements, with quadratic error
\(O(\beta^2)\). In the third case the corresponding errors are
\(O(AT+T^2)\). Each is \(O_\eps(\err)\). Uniform independence of the
differences gives the three orders, since \(\beta=o(T)\).
Dropping terms of order \(A^2\) gives \eqref{eq:median}, where the
objective is a sum of weighted absolute deviations plus a constant.
The one-sided derivatives give the median assertion.
\end{proof}

\subsection{The best fits when the nominal mean is one}

At \(N=2^L\), the minima have simple formulas even at the smaller
scale \(\beta\). We keep \(A,T,\beta\) at their actual values.

\begin{cor}\label{cor:best}
If \(N=2^L\), then
\begin{align*}
 d_P&=(A+A^2-2\beta)/e+O_\eps(\err),\\
 d_H&=\beta/e+O_\eps(\err),\\
 d_Q&=(73T-23\beta)/(24e)+O_\eps(\err).
\end{align*}
The respective means can be taken to be \(\mu-A+A^2,\mu-\beta\)
and \(\mu+2T-\beta\) within this accuracy. The latter two second
coefficients can be taken to be \(A-2\beta\) and \(A+3T-2\beta\).
\end{cor}
\begin{proof}
In the objectives replace \(\mu\) by one in the differences.
This costs \(O(A|\mu-1|)=O_\eps(\err)\), by \eqref{eq:alpha}
and the displacement bounds. Below \(D_j=D_j(1)\).

In \eqref{eq:median}, the value \(-1\) occurs at \(k=0,2\)
with combined weight \(3/(2e)\), while the total weight is \(2/e\).
The objective increases by at least \(|t+1|/e\) from its minimum.
Thus in \eqref{eq:optp} we need only \(x=-A+O(A^2)\), and may
replace \(x^2/2\) by \(T\). The residual at one is
\((-A-A^2+2\beta)/e\), since \(D_1\{1\}=0\). Its negative gives
a lower bound on half the norm. Take \(x=-A+A^2\). The residuals
at zero and two are \((A^2-\beta)/e\) and \((2A^2-\beta)/(2e)\).
At \(k\ge3\), \(D_2+D_1\) is strictly positive.
The correction is
\(T(D_4-D_2-2D_1)+\beta D_3\), nonnegative for all sufficiently
large \(k\) by the leading terms of the two polynomials after
division by \(\Pi_1\{k\}\). The finitely many remaining positive
atoms stay positive for large \(N\). This proves the first formula.

For the other two minima put
\[
 R_3=D_3+D_1+2D_2,\qquad R_4=D_4-2D_1-3D_2.
\]
Their generating functions are \(e^{z-1}z^2(z-1)\) and
\(e^{z-1}z^2(z-1)(z-3)\). For \(n\ge0\) their masses at \(n+2\)
are \((n-1)\Pi_1\{n\}\) and \((n^2-5n+3)\Pi_1\{n\}\).
The function equal to \(1/2\) at zero, one at two and zero
elsewhere annihilates \(D_1,D_2\). It detects the full negative
mass \(1/e\) of \(R_3\). This proves the second formula.

For the last formula \(TR_4+\beta R_3\) is negative exactly at
\(3,4,5,6\) for large \(N\). Take the function equal to one there,
\(359/720\) at zero, \(119/120\) at one and zero elsewhere.
Direct summation gives zero against \(D_1,D_2\). The residual
vanishes at zero and one, so this test detects its entire negative
mass \((73T-23\beta)/(24e)\). Both tests have values in \([0,1]\)
and so give lower bounds for half the norm of every competing
zero-mass residual. The displayed choices attain them.
\end{proof}